\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[width=5.48in,height=8.25in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{booktabs,xcolor,fancyhdr}
\definecolor{ink}{RGB}{20,64,83}
\definecolor{link}{RGB}{19,87,114}
\usepackage[colorlinks,allcolors=link,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Symmetric powers of virtual surfaces and Kapranov zeta functions},pdfauthor={},pdfsubject={Algebraic geometry},pdfkeywords={symmetric products, motivic zeta functions, complex surfaces}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\LL}{\mathbb L}
\newcommand{\B}{\mathcal B}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\Sig}{\mathfrak S}
\newcommand{\calM}{\mathcal M}
\newcommand{\wt}{\operatorname{wt}}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\tors}{tors}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\Large\bfseries Symmetric powers of virtual surfaces\\[4pt]
and Kapranov zeta functions\par}
\end{center}
\begin{abstract}
Consider an integral linear combination of complex varieties of dimension at most two, allowing also affine twists of points and curves. Collect the non-uniruled surface components by birational class. If the resulting sum vanishes, the Kapranov series is rational. Otherwise all positive coefficients are algebraically independent, the series is differentially transcendental, and the input generates a free normalized pre-$\lambda$ ring. The same criterion holds modulo the affine line and on passing to maximal rationally connected bases. We prove this by recovering iterated symmetric operations from permutation quotients and controlling cancellation with arbitrary signs. In Kodaira dimension zero the proof uses integral cohomology of the Albanese fibre of a Hilbert square. For bielliptic surfaces of canonical order two we recover the canonical marking on the base and the translation subgroup on the fibre.
\end{abstract}

\section{The criterion}\label{sec:intro}
Let $K=K_0(\Var_{\C})$ be the ring with the scissor relation and Cartesian product. We use reduced varieties and write $\LL=[\mathbb A^1]$. For a quasi-projective variety $X$ the Kapranov series is
\[
 \sigma_t([X])=\sum_{n\ge0}[\Sym^n X]t^n.
\]
Stratification by the number of points in a closed subvariety gives
$\sigma_t(u+v)=\sigma_t(u)\sigma_t(v)$. This defines the series for all classes by stratification and formal inversion. Write
\[
 Z_a(t)=\sigma_t(a)=1+\sum_{n\ge1}A_n t^n,\qquad A_n=\sigma^n(a).
\]
A normalized pre-$\lambda$ ring, in this symmetric convention, is a commutative unital ring with this additive-to-multiplicative law, first coefficient the identity, and $\sigma_t(1)=(1-t)^{-1}$. No identities on products or composites are imposed.

Let $\B$ be the monoid of birational classes of smooth connected projective non-uniruled varieties, including a point. Write $R=\Z[\B]$. Section~\ref{sec:measure} constructs maps preserving the operations
\begin{equation}\label{eq:maps}
 K\longrightarrow K/(\LL)\longrightarrow R .
\end{equation}
Denote the composite by $\mu$. On a smooth connected projective variety it returns the basis element of the maximal rationally connected base.

\begin{theorem}\label{thm:main}
Suppose $a$ is a finite integral combination of varieties of dimension at most two and terms $\LL^j[C]$ with $j\ge0$ and $\dim C\le1$. In the first part of this expression count each irreducible component of dimension two with the coefficient of its variety. The following are equivalent.
\begin{enumerate}
\item Some non-uniruled birational class has nonzero total count.
\item $a$ freely generates a normalized pre-$\lambda$ subring.
\item The $A_n$, $n\ge1$, are algebraically independent over $\Z$.
\item $Z_a$ is differentially transcendental over $\Q(t)$.
\item $Z_a$ is irrational over $K$.
\end{enumerate}
The equivalence holds also with $a$ and its coefficients replaced by their images in either target of \eqref{eq:maps}, with rationality taken over that target. In the free case $A_2,A_3,\ldots$ jointly generate a free normalized pre-$\lambda$ subring on this countable set.
\end{theorem}

Here and below a rational series over $D$ is a quotient of polynomials over $D$ whose denominator has invertible constant term. We test differential polynomial identities for $d/dt$ in $(\Q\otimes_{\Z}D)((t))$. This avoids assigning a fraction field to a ring with zero divisors. Algebraic independence means injectivity from the polynomial ring, including its constant subring.

\subsection{Background}
Kapranov introduced the series in \cite{kap}. Larsen and Lunts constructed the stable birational measure \cite{ll1} and proved the rationality criterion for a complex surface \cite{ll2}. Shein's theorem on $\LL$-rational singularities of symmetric powers \cite[Theorem 1.4]{shein} makes it possible to use smooth models modulo $\LL$ in arbitrary dimension. For smooth complex projective varieties of dimension at least two he also gives an obstruction to rationality from nonnegative Kodaira dimension or nonzero differential forms of positive even degree. Ershov \cite[Theorem 14.13]{ershov} uses unramified classes to distinguish symmetric powers, including examples with rationally connected source. Our quotient $R$ loses that kind of information. We do not claim that rationality can be read from $R$ for unrestricted inputs.

The change from an actual surface to a virtual sum poses a geometric problem. For instance, if $a=[S]-[T]$, the first two coefficients are
\[
 [S]-[T],\qquad [\Sym^2 S]-[\Sym^2 T]-[S][T]+[T]^2 .
\]
Even a term of smallest possible plurigenus can disappear in a signed sum. One must control which presentations of the same birational class occur, with which coefficients. Products of abelian varieties in particular need not have unique factorization. The low-dimensional consequence of Ganz's work \cite{ganz} used in Section~\ref{sec:abelian} is about nilpotence in a monoid ring, a weaker property than general cancellation.

\subsection{Proof structure}
We first separate formal operations by forests. In positive Kodaira dimension an extremal plurigenus removes splittings at internal nodes. For general type we recover an ordered canonical model by tangent endomorphisms. In Kodaira dimension one the generic Albanese and its torsor recover enough of the ordered Iitaka model. In Kodaira dimension zero we replace immediate symmetric powers by Hilbert schemes. The argument for surfaces with irregularity zero keeps every splitting. Abelian surfaces require a cycle-index argument. For bielliptic surfaces we retain individual canonical characters. The hardest case occurs when these characters have order two and several separate signed sums vanish. Sections~\ref{sec:square}--\ref{sec:base} establish the extra geometric invariant needed there. Section~\ref{sec:finish} finishes the equivalence and the assertions about simultaneous generators.

\tableofcontents

\section{The two quotients and the dimension filtration}\label{sec:measure}
\subsection{The affine-line identity}
For any $u\in K$ and $j\ge0$ we have
\begin{equation}\label{eq:affine}
 \sigma_t(\LL^j u)=\sigma_{\LL^jt}(u).
\end{equation}
For $j=1$ and $u=[X]$, stratify $\Sym^n X$ by multiplicities. After ordering the distinct support points the inverse image for $\Sym^n(X\times\mathbb A^1)$ has one factor $\Sym^h\mathbb A^1$ per point of multiplicity $h$. Each such factor is affine $h$-space by polynomial coefficients. Changing the ordering permutes equal factors linearly. Descent along the finite étale ordering torsor gives a vector bundle of rank $n$ over the stratum. One may construct these strata directly from the ordered configuration spaces modulo the permutations of equal multiplicities. The resulting parametrizations agree piecewise with their images since bijective morphisms in characteristic zero are piecewise isomorphisms. This gives the identity by additivity, then by iteration. It gives the operations on $K/(\LL)$ since the series of any element of $(\LL)$ reduces to one.

\subsection{Maximal rationally connected bases}
For an irreducible variety $X$ let $b(X)$ be the birational class of the base of the maximal rationally connected fibration of a smooth projective model. We use the rational quotient theorem and the composition and base theorems for rationally connected fibrations \cite{kollar,ghs}. These give
\[
 b(X\times Y)=b(X)b(Y),\qquad
 b(X)=b(Y)
\]
where the second equality assumes a dominant rational map $X\dashrightarrow Y$ with rationally connected general fibre. Indeed a fibration with rationally connected general fibre onto a non-uniruled base realizes the rational quotient. Products of such bases are non-uniruled, by projecting rational curves through very general points. For the second assertion compose with the rational quotient of $Y$ after resolving the maps. These arguments take general fibres on projective models.

By \cite{ll1}, $K/(\LL)$ is the monoid ring of stable birational classes of smooth connected projective varieties. The rule $[X]\mapsto e_{b(X)}$ on these generators defines a ring map to $R$ since projective space is rationally connected. It has a ring section given on basis elements by smooth projective representatives.

\begin{prop}\label{prop:measure}
There is a normalized pre-$\lambda$ structure on $R$ making both maps preserve symmetric operations. On a basis element it is
\[
 \sigma_t(e_B)=\sum_{n\ge0}e_{b(\Sym^n B)}t^n .
\]
\end{prop}
\begin{proof}
The rule is independent of birational models by common dense opens, and it extends multiplicatively on addition using the free abelian basis. For smooth projective $X$, Shein's theorem identifies $[\Sym^n X]$ modulo $\LL$ with the class of a smooth projective resolution. If the base $B$ has positive dimension, the induced rational map of symmetric powers has general fibre the product of $n$ rationally connected fibres over distinct points, after ordering those points. If $B$ is a point, the target symmetric power is a point and the source is dominated by the rationally connected product $X^n$. A resolution is then rationally connected. These arguments give compatibility of the maps. The compatibility proved here concerns the two forward maps.
\end{proof}

\subsection{The two-dimensional part}
Give $R$ the grading by the dimension of the basis varieties. The formula of Proposition~\ref{prop:measure} gives
\begin{equation}\label{eq:bound}
 \deg \sigma^m(u)\le m\deg u
\end{equation}
for $u\ne0$, interpreting $\deg0=-\infty$. In fact expand products of series and their inverses. In any coefficient a contribution with factors of orders $j_i$ coming from basis elements of dimensions $d_i$ has degree at most $\sum j_i d_i$.

In dimension at most two one can take the disjoint dense opens of the top components of a variety and replace each by a smooth projective model up to a difference in smaller dimension. Induction handles the remaining terms. A non-uniruled surface is its own rational quotient. The base of a uniruled surface has smaller dimension. Positive affine twists disappear under $\mu$. Consequently
\[
 \mu(a)_2=\sum_S c_S e_S ,
\]
where $c_S$ is exactly the count of Theorem~\ref{thm:main}. In particular the test is independent of presentation. For example two birational compactifications with different boundaries contribute the same count. Nothing in the criterion requires cancellation of the boundaries in $K$.

\begin{theorem}\label{thm:R}
Every element of $R$ of degree exactly two freely generates a normalized pre-$\lambda$ subring.
\end{theorem}
We prove this theorem in the next sections. It applies to any lift whose image has degree exactly two, without a dimension bound on the lift.

\section{Forests, repetitions and signs}\label{sec:forest}
\subsection{The formal algebra}
A tree is a leaf $x$ or a pair $(m,F)$ with $m\ge2$ and $F$ a nonempty finite multiset of trees. A multiset of trees is called a forest. Its monomial is the product of its tree variables, with empty product $1$. Put
\[
 \wt(x)=1,\quad \wt(F)=\sum_{T\in F}\wt(T),\quad
 \wt((m,F))=m\wt(F).
\]
Repetitions in a multiset are counted with their multiplicities. There are finitely many forests of bounded weight, by induction. These definitions allow a set of distinct leaf labels as well.

\begin{lemma}\label{lem:free}
The polynomial ring over $\Z$ on the trees is the free normalized pre-$\lambda$ ring on the leaves, with
\[
 \sigma_t(F)=1+Ft+\sum_{m\ge2}(m,F)t^m
\]
for nonempty forests.
\end{lemma}
\begin{proof}
The monomials form an additive basis. Specify the series on $1$ by normalization and extend using multiplication and integer powers of series. The first coefficient is additive and has the prescribed value on the basis. Given the images of the leaves in another such ring, each tree image is forced by recursion, evaluating $(m,F)$ as $\sigma^m$ of the image of $F$. The resulting polynomial homomorphism respects the operations on every forest, and hence on every element.
\end{proof}

The weight counts expanded leaves. The number $k(F)$ of leaf positions in the written expression counts the child of a node only once. For instance $(3,x(2,x))$ has weight nine and two written leaf positions. In a relation we distinguish these two numbers.

\subsection{Expanding a virtual class}
Evaluate forests at $a\in R$ of degree two. At weight $N$ the component in degree $2N$ uses only the surface terms of $a$, by \eqref{eq:bound}. More precisely the bound is strict in any expansion containing a lower-dimensional contribution, by induction under products and positive-order repetitions. We may therefore work with a signed sum $b=\sum c_S e_S$ of distinct non-uniruled surfaces and examine degree $2N$ in a relation with greatest weight $N$.

At a node of order $m$ keep a list of the child entries $c e_D$ before combining equal basis classes. Form the product of their series
\[
 \left(1+\sum_{j\ge1}e_{b(\Sym^j D)}t^j\right)^c .
\]
In this formula only, $b(\ )$ denotes the rational quotient. A term using just one positive part $m$ from one entry will be called unsplit at that node. Its coefficient is $c$, also when $c<0$. Every other choice has at least two positive parts summing to $m$. The binomial theorem in formal series justifies this expansion even for negative $c$. Each part repeats the chosen child presentation identically. Coefficients of distinct entries with identical classes can be kept separate because their series multiply.

A product corresponds to disjoint supports with the product group. A positive part $j$ over a child with permutation group $H$ gives the wreath action $H^j\rtimes\Sig_j$ permuting $j$ identical blocks. A part of size one leaves the child unchanged. The resulting group preserves surface labels. On an unsplit presentation there is one orbit of expanded leaves per written position, by induction. Its coefficient is the product of the input coefficients once per orbit. For clarity, the unsplit term of $\sigma^m(c e_S)$ has coefficient $c$ while $c^m$ would count independent assignments to the expanded leaves.

\begin{lemma}\label{lem:age}
Each surface presentation is represented by a quotient of a product of $N$ smooth minimal surfaces by the indicated permutation group. The quotient has canonical singularities, is non-uniruled on a smooth projective model, and has dimension $2N$. Its Kodaira dimension is the sum of the Kodaira dimensions of the expanded surfaces.
\end{lemma}
\begin{proof}
Use the classification and abundance for surfaces \cite{beausurf,bhpv}. All the surfaces have nonnegative Kodaira dimension and semiample canonical bundle. For a stabilizer element, a cycle of length $j$ contributes
$2\sum_{h=1}^{j-1}h/j=j-1$ to the age. The tangent map around a cycle is the identity on the repeated factor. There are no pseudoreflections and the Reid--Tai criterion gives canonical singularities \cite{reid}. Compare also the result on symmetric powers in \cite{aa}. The quotient map is étale in codimension one. Pullback identifies the rational canonical divisor with the canonical divisor of the product. A sufficiently divisible multiple descends with its sections given by invariants. This follows on the free open by descent, then everywhere by normality for Cartier multiples. On a resolution the sections agree by nonnegative discrepancies.

The induced morphism of the product by a sufficiently divisible multiple has image of dimension the sum in the assertion. Taking the finite quotient preserves this dimension, since the section algebra is integral over its invariant subalgebra. Some plurigenus is positive, which excludes uniruledness. This also justifies the quotient description recursively. Replacing a previous quotient by a smooth model leaves its symmetric powers birational, and taking the rational quotient at that stage preserves the birational class.
\end{proof}

\subsection{Successive comparisons}
We use the following principle. On the finite presentations for each forest apply a sequence of minimizations or maximizations. At each step only compare those retained by previous steps. Each quantity must be intrinsic on the retained set, so equal basis classes there cannot be separated by it. If surviving classes determine the forest and their total signed contribution is nonzero for each forest, linear independence follows. Indeed take the best list of comparison values across all forests of maximal weight in a putative nonzero relation. A class attaining this list can occur only among survivors for its own forest. A nonzero contribution at this list is therefore uncancellable. This argument allows the optimal numbers themselves to depend on the forest.

By Lemma~\ref{lem:age}, maximizing Kodaira dimension selects exactly the surfaces of largest occurring Kodaira dimension. An assignment using one label throughout attains this bound. For positive maximum we have one more comparison.

\begin{lemma}\label{lem:pluri}
If the maximum Kodaira dimension is positive, take a common sufficiently divisible even $h$ with $P_h(S)=h^0(S,hK_S)\ge2$ for all retained surfaces. Minimizing $P_h$ leaves exactly unsplit presentations with all labels of smallest $P_h$.
\end{lemma}
\begin{proof}
At products these dimensions multiply. At a part of order $j$ with child dimension of sections $u$ the dimension becomes $\binom{u+j-1}{j}$ by invariants in the tensor power. All varieties repeated have even dimension. We can take $h$ divisible enough for all finitely many quotients being compared, and the identifications with smooth models are compatible with permutations. For $u\ge2$ multiplication of monomials of given positive degrees summing to $m$ surjects onto the degree $m$ monomials in $u$ variables. With two or more parts, one occurrence of the second variable can be put in different parts. Thus the product of the counts strictly exceeds the unsplit count. Strict increase in $u$ and induction prove the assertion.
\end{proof}

\section{Recovering forests from permutation data}\label{sec:perms}
We will use an actual permutation action in three cases and only cycle counts in the abelian case. Both statements concern the full groups given by products and wreath actions, before taking geometric invariants.

\subsection{Recovery with labels}
\begin{lemma}\label{lem:action}
The permutation action of a forest with coloured leaves, up to a bijection conjugating its image group and respecting colours, determines that forest with its colours.
\end{lemma}
\begin{proof}
Call an invariant subset independent if every permutation in the group can be restricted to it and extended by the identity on the complement while remaining in the group. The minimal nonempty such sets are precisely the separate trees. In fact a subset is a union of orbits. For a non-leaf tree every orbit meets each root block, and the root makes the same arbitrary block permutation on all orbits. Restricting a nontrivial block permutation to a proper nonempty union of orbits inside that tree is impossible. The product structure gives the converse.

In a nontrivial tree choose any orbit. The root blocks on this orbit form the coarsest invariant partition other than the indiscrete partition. To see this, a part meeting two blocks must contain them both, since the independent internal group in either block acts transitively on its intersection with the orbit and fixes a point of the part in the other. The partition it induces by unions of whole blocks must be indiscrete by primitivity of $\Sig_m$. This proof also covers singleton blocks. Thus the number $m$ and the kernel on the blocks are recovered. This kernel acts by the product of $m$ copies of the child forest. Its orbits and independent subsets give that forest recursively, dividing multiplicities by $m$. A single fixed point retains its colour. This proves the assertion by induction on size.
\end{proof}

\subsection{Recovery with cycle counts}
For a permutation group $H$ on a finite set let
\[
 C_H=\frac1{|H|}\sum_{g\in H}\prod_{j\ge1}x_j^{c_j(g)},
\]
where $c_j(g)$ counts cycles of length $j$. Write $C_F$ for the cycle index of an uncoloured forest. It is a product over the trees. With $\psi_j(x_i)=x_{ij}$ and $P=C_F$ we have
\begin{equation}\label{eq:wreath}
 C_{(m,F)}=\frac1{m!}\sum_{\tau\in\Sig_m}\prod_{j\ge1}(\psi_j P)^{c_j(\tau)} .
\end{equation}
Indeed the product of independent uniform internal permutations around a block cycle is uniform, and a cycle of length $i$ in this product gives a cycle of length $ij$ on the letters.

\begin{prop}\label{prop:cycle}
The cycle index determines an uncoloured forest.
\end{prop}
\begin{proof}
First suppose the polynomial of a single non-leaf tree is given. Write $D$ for its largest index and $J$ for the largest index in a monomial divisible by $x_1$, counting $1$ itself. If $L$ is the largest possible cycle length of the child, then
\[
 D=mL,\qquad J=(m-1)L,\qquad m=D/(D-J).
\]
A fixed point forces a fixed block. The second upper bound is attained by using the identity in that block and cycling the other blocks with internal product attaining $L$. This includes $m=2$.

Weighted degree with $\wt(x_j)=j$ gives the tree weight $mn$, where $n$ is the child weight. In \eqref{eq:wreath} only the identity term $P^m/m!$ has $x_1$-degree greater than $(m-2)n$. This recovers the coefficients of $P^m$ down through degree $(m-1)n$. They determine $P$ by taking the positive leading root and then solving successively for its remaining coefficients. If $p_i$ is the coefficient of $x_1^{n-i}$, the new term at step $i$ is $mp_0^{m-1}p_i$ with $p_0>0$.

We next prove multiplicative independence of distinct tree polynomials, even before knowing that the polynomials distinguish all trees. Cancel identical factors in a proposed equality of two products. If only $x_1$ remains there is nothing to prove. Otherwise take the greatest index $D\ge2$ still present. Choose a factor involving $x_D$ of largest weight $N$ among such factors, say on the left. Specialize $x_2,\ldots,x_{D-1}$ to positive real values algebraically independent over $\Q$, retaining $x=x_1,y=x_D$. Divide every factor by its positive leading coefficient in $x$, which preserves the product equality since leading coefficients multiply.

No monomial of a tree involving $y$ as its greatest variable can contain both $x$ and $y$, by the strict bound $J<D$. Hence the chosen factor has the form
\[
 A(x)+B(y),\qquad A(x)=x^N+\cdots,\quad B(y)=b y^s+\cdots
\]
with $b>0$ and $s>0$. As real $y\to+\infty$ it has roots $x(y)$ satisfying
\[
 y^{-s/N}x(y)\longrightarrow b^{1/N}\exp(\pi\mathrm i/N).
\]
This follows by rescaling the equation to one converging to $z^N+b=0$ at a simple root. Along an unbounded sequence some fixed factor on the right vanishes at these roots. It involves $y$, since $|x(y)|\to\infty$. Write it as $\widetilde A(x)+\widetilde B(y)$ with $\widetilde A$ monic of degree $N'\le N$.

If $N'<N$, the imaginary part of $\widetilde A(x(y))$ divided by $|x(y)|^{N'}$ tends to $\sin(\pi N'/N)>0$, contradicting reality of $\widetilde B(y)$. Thus $N'=N$. The same argument for $A-\widetilde A$, of degree less than $N$ if nonzero, forces this difference to be constant. The full difference now vanishes for infinitely many $y$ and is identically zero. Algebraic independence of the specialization gives proportionality over $\Q$ before normalization, and evaluation at all ones gives equality. This contradicts the cancellation of identical factors.

Finally induct on weight. A tree is recovered by its root and its child polynomial, and multiplicative independence recovers the multiset of smaller tree polynomials in that child. Once the tree assertion is proved, the same independence separates arbitrary forests.
\end{proof}

\section{Canonical models of general type}\label{sec:gen}
Assume the greatest surface Kodaira dimension is two. Apply the two comparisons in Section~\ref{sec:forest}. For a surviving presentation write $Y_i$ for the canonical models of the expanded labels and $G$ for the forest permutation group. Its canonical model is
\begin{equation}\label{eq:can}
 Z=(Y_1\times\cdots\times Y_N)/G .
\end{equation}
Indeed the canonical ring in sufficiently divisible degrees on smooth models is the invariant section ring of the external product of the canonical polarizations, by Lemma~\ref{lem:age}. Taking $\Proj$ gives \eqref{eq:can}. Surface canonical models are normal with canonical singularities and ample rational Cartier canonical class. The canonical model of a presentation is intrinsic to the birational class by invariance of pluricanonical sections.

\subsection{An action on tangent projectors}
For a smooth connected $U$ choose a geometric base point. Consider the directed union
\[
 \mathcal E(U)=\varinjlim_{V\to U} H^0(V,\mathcal End(T_V))
\]
over connected pointed finite étale covers, with injective pullbacks. Pointed Galois covers are cofinal. Their actions give an action of the étale fundamental group, using inverse pullback if needed to obtain a left action. Removing a closed subset of codimension at least two changes neither covers nor sections, by purity \cite{purity} and extension for locally free sheaves. Passing to one connected finite étale cover gives the same algebra and restricts the action to the corresponding subgroup, by common refinement.

\begin{lemma}\label{lem:projector}
For $U=Y_{\rm reg}$ with $Y$ a surface canonical model, this algebra stabilizes on a finite Galois cover, with one or two primitive central idempotents. Every connected finite étale cover of $U$ has no global vector fields and has only constant regular functions.
\end{lemma}
\begin{proof}
Normalize $Y$ in the function field of such a cover $V$. The resulting normal projective $\overline V$ is finite over $Y$ and étale in codimension one. Its canonical class pulls back from $Y$. It has canonical singularities. Indeed if the divisorial ramification index over a valuation below is $e$, the log discrepancy above is $e$ times the log discrepancy below. This follows on normalizing a model extracting the lower divisor, where the ramification coefficient at the generic point is $e-1$ in characteristic zero. The lower log discrepancy is at least one. The missing set in $\overline V$ has codimension at least two.

Guenancia's polystability theorem \cite[Theorem A]{guenancia} applies with empty boundary. The reflexive tangent sheaf is polystable for the ample canonical polarization, of negative slope $-K_{\overline V}^2/2$. A nonzero section would inject the structure sheaf of slope zero. Its endomorphism sheaf is reflexive, and a decomposition into stable reflexive factors of the same slope with multiplicities $m_j$ has global endomorphism algebra $\prod_j\operatorname{Mat}_{m_j}(\C)$, indexing distinct stable factors. Indeed a nonzero map between stable factors is generically an isomorphism by the slope inequalities for kernel and image, and the determinant has no divisorial zeros by equality of slopes. Reflexivity gives an isomorphism and simplicity follows over $\C$. This bounds the dimension of the algebra by four and the number of central factors by two. The statements on $V$ follow by extension. Choose a Galois cover of maximal algebra dimension. Every refinement has the same algebra, proving stabilization. In particular the centre can be taken after stabilization.
\end{proof}

Let $r_i$ be the number of these idempotents for $Y_i$ and $H_i$ the permutation image on them. Delete the singular loci and the diagonals between copies of the same model from the ordered product. The resulting open maps by a free $G$-cover onto an open of $Z_{\rm reg}$ with complement of codimension at least two. On the ordered smooth product, products of finite covers are cofinal. In the topological fundamental group of the product any finite-index subgroup contains the product of its intersections with the factors. Riemann existence and purity give the asserted cofinality on the deleted open as well.

The tangent endomorphism algebra on such a product is the product of the separate algebras. Every off-diagonal section has a vector-field factor and vanishes by Lemma~\ref{lem:projector}. The other factors of a diagonal section contribute only constants. Taking identical Galois covers on identical copies gives an action on the primitive central idempotents of $\mathcal E(Z_{\rm reg})$ in blocks of sizes $r_i$. It has independent internal images $H_i$ and outer permutation action $G$. Indeed over the free open the product cover has the product deck group extended by the literal permutations. Thus the number of idempotents and order of the permutation image are
\begin{equation}\label{eq:orders}
 \sum_i r_i,\qquad |G|\prod_i |H_i|.
\end{equation}

\subsection{Reconstructing the ordered model}
Minimize the first quantity of \eqref{eq:orders} and then maximize the second. For each forest the outer action is now fixed. The minima and maxima are attained by uniform assignment, so all surviving labels have common smallest $r_0$ and common greatest internal order at that $r_0$. Using the original finite list determines these numbers independently of the forest. The internal action is either trivial or the swap on two objects.

The subgroup defining the ordered cover of the free open is intrinsic among the remaining presentations. If the internal action is trivial it is the kernel of the action on idempotents, because every outer block permutation is visible. Otherwise it is the inverse image of the subgroup generated by transpositions in the observed permutation image. Each internal swap occurs independently and any nontrivial permutation of blocks moves at least four objects. Hence that subgroup is exactly the internal product. In particular, after normalizing $Z$ in the recovered field we obtain the ordered product $\prod Y_i$, by finiteness and normality. The construction does not have to identify components of the singular locus coming from the surfaces.

For later comparison of forests, the observed cycle index is $C_F$ with
\[
 x_j\longmapsto x_j^{r_0}\quad\text{or}\quad
 x_j\longmapsto (x_j^2+x_{2j})/2
\]
according to the two alternatives. This follows by the independent internal products around cycles as in \eqref{eq:wreath}. Each substitution is injective, since each successive image contains a highest-index variable absent from all preceding images, with positive degree in that variable. Proposition~\ref{prop:cycle} recovers the forest.

\subsection{Refining products}
\begin{lemma}\label{lem:refine}
For a normal projective variety presented as a product of positive-dimensional varieties without vector fields, the multiset of indecomposable projective factors is unique up to isomorphism.
\end{lemma}
\begin{proof}
Consider two presentations $\prod A_i=\prod B_j$. The factors are normal by restriction to slices of the normal product, or by pulling integral rational functions back from affine factor opens. They have no vector fields since such fields pull back as summands of the product tangent sheaf. For the two decompositions work on the common smooth locus. Every endomorphism of the tangent bundle preserves the $A_i$ summands by the same off-diagonal vanishing as above, using extension of the reflexive tangent sheaf on each factor. In particular this holds for the $B_j$ projectors.

Take slices $A_i(p)$ and $B_j(p)$ through a general smooth point $p$. Write $C_{ij}$ for the reduced image of $A_i(p)$ in $B_j$. Its dimension is the generic rank of the projection on this slice by characteristic zero. That rank is the rank of the corresponding idempotent on the $A_i$ summand. The ranks add to $\dim A_i$ by orthogonality and completeness. The closed irreducible slice in $\prod_j C_{ij}$ therefore equals that product. Intersecting it with $B_j(p)$ gives $C_{ij}$ up to isomorphism. The reverse argument gives $B_j\simeq\prod_i C_{ij}$. This common refinement proves uniqueness for decompositions into indecomposables, after omitting points. Existence follows by decreasing dimension.
\end{proof}

Order the finitely many indecomposable types occurring for the permitted surfaces and record their multiplicities as a vector. Distinct labels give distinct vectors since their canonical models determine the birational classes. By ordered recovery and Lemma~\ref{lem:refine}, the sum of these vectors over the expanded leaves is intrinsic. Its lexicographic minimum forces a single label at every leaf. Indeed lexicographic order is strictly translation invariant and this uniform assignment is allowed. Its coefficient is $c_S^{k(F)}\ne0$ in the unsplit expansion. This proves Theorem~\ref{thm:R} when general type occurs.

\section{The ordered Iitaka base in Kodaira dimension one}\label{sec:one}
Suppose now that the largest surface Kodaira dimension is one. After Lemma~\ref{lem:pluri} all labels are minimal properly elliptic surfaces with morphisms $f_i:S_i\to C_i$ to smooth projective curves and connected fibres. We choose $h$ there so that $hK_{S_i}=f_i^*L_i$ with $L_i$ ample, as permitted by the surface classification. The generic fibres are smooth genus-one curves, possibly without a rational point.

\subsection{The polarization and the generic fibre}
For a surviving presentation the canonical ring in degrees divisible by $h$ is
\[
 \bigoplus_{k\ge0} H^0\left(\prod_i C_i,
       \left(\boxtimes_i L_i\right)^{\otimes k}\right)^G .
\]
Use the same line bundle and identification on repeated labels. Connected fibres and the invariant pluricanonical formula give the equality. Thus the Iitaka base is $D=(\prod_i C_i)/G$. Its polarization is recovered up to sufficiently divisible power by $\Proj$ and its twisting sheaf, pulling back to the corresponding power of the external polarization. For instance pass to a common Veronese generated in degree one, with invariant sections generating that power upstairs. Base-point freeness also follows by multiplying translates of a section nonzero on an entire finite orbit.

Put $K_0=\C(D)$ and $K_1=\C(\prod C_i)$. The latter is a Galois extension with group $G$ since permutations act faithfully. The generic fibre becomes a product of genus-one curves over $K_1$. It is a torsor over $K_0$ under its Albanese $A$, since the descent maps respect the natural actions of the Jacobians and permute the copies. This smooth projective model of the generic fibre is intrinsic. A birational map between abelian torsors is an isomorphism, by extension of rational maps to abelian varieties on smooth varieties after passing to an algebraic closure and applying the same assertion to the inverse \cite{mumford}. Over the closure it is translation followed by a group isomorphism, and compatibility with the induced group isomorphism descends. Thus $A$ and the torsor are recovered, together with the polarized base.

\begin{lemma}\label{lem:curves}
An isomorphism between products of smooth projective curves preserving external ample polarizations up to common power permutes the curves and is a product of isomorphisms after the permutation.
\end{lemma}
\begin{proof}
A component mapping onto a curve of genus at least two is nonconstant on some coordinate slice, hence has positive constant degree on the parallel slices. Differentiating the family in the other directions gives sections of the pulled-back tangent line, zero by negative degree. It therefore depends only on that coordinate. This coordinate has genus at least two by Hurwitz, and the inverse gives the matching.

A rational source curve maps constantly to every positive-genus curve. A component to $\PP^1$ depending on this rational curve can depend on no other coordinate. On a two-curve slice $\PP^1\times C$ positive degrees in both directions would give positive self-intersection by the projective bundle formula, whereas the pullback of a point has square zero. The isomorphism and its inverse now match the rational curves.

On the elliptic coordinates we have a group isomorphism of products and a translation possibly depending on the higher-genus factors. Rigidity of homomorphisms makes the group isomorphism constant in those parameters. It respects the product polarizations in cohomology. Transport a target coordinate projector. It becomes an integral orthogonal projection for the positive Hermitian form of the source polarization. Each diagonal entry acts by a real scalar in $[0,1]$ preserving the elliptic lattice, hence by zero or one. The squared norm of the projection of a coordinate unit vector is this scalar. Thus each coordinate is killed or fixed, and a rank-one projector selects exactly one coordinate.

Finally a nonconstant translation depending on a higher-genus curve would give a nonzero mixed component of the pulled-back area class on the elliptic coordinate times that curve. Indeed addition pulls the area form back with the alternating cross term, and a nonconstant curve map injects first cohomology from the elliptic curve. No other target uses the same elliptic source coordinate. Externality forbids that component. This proves the lemma.
\end{proof}

\subsection{Recovering the ordering field}
Denote by $E_i$ the Jacobians of the coordinate generic curves. Count the constant isogeny factors of $A$ over $\overline K_0$ with multiplicities by complete reducibility \cite{mumford}. An elliptic curve isogenous to a constant one has constant $j$, since finite subgroups of a constant elliptic curve are defined over the constants. If varying $j$ occurs among the allowed labels, minimize the count to zero. All the $j$-invariants on the product are now algebraically independent since they are nonconstant functions of independent curve coordinates. Modular equations show that the elliptic factors are pairwise nonisogenous. Equivalently, an isogenous curve would have modulus algebraic over the field of its partner by finiteness of subgroups of any fixed order.

The absolute Galois group acts on the primitive central idempotents of $\End^0(A_{\overline K_0})$, rational endomorphisms up to isogeny. The action over $K_1$ fixes every factor, and the residual action is the faithful permutation action on the letters. Its kernel thus cuts out $K_1$.

Otherwise every modulus is constant. Choose a constant complex isogeny class represented by an elliptic curve $E$ and maximize its multiplicity to $N$. We can choose any one class that occurs. Each Jacobian in this class becomes a constant elliptic curve over a cyclic splitting extension given by its twist, with image order $s_i\in\{1,2,3,4,6\}$. For $D_E=\End^0(E)$ choose an embedding $D_E\hookrightarrow\C$. On the space
\[
 W=\Hom(E_{\overline K_0}, A_{\overline K_0})
           \otimes_{\Z}\Q\otimes_{D_E}\C
\]
the finite Galois image is the monomial group
\begin{equation}\label{eq:mono}
 \left(\prod_i\mu_{s_i}\right)\rtimes G .
\end{equation}
Indeed, over the ordered base take the product of the connected splitting covers of the individual curves, with identical choices on repeated factors. The product is connected and all deck transformations act independently. Permutations of repeated factors lift literally. Each elliptic Hom space up to isogeny is one-dimensional over $D_E$ and postcomposition by the twisting subgroup acts faithfully. These give the indicated group and exhaust the extension degree. Maximize its order. For this fixed forest the outer group is fixed, so the comparison forces every $s_i$ equal to the greatest available $s$.

If $s=1$ or $2$, the field of definition of all of $A[2]$ is exactly $K_1$. A sign twist fixes the full two-torsion over the ordered field and any nontrivial permutation moves the summands. For $s>2$ take the subgroup of \eqref{eq:mono} generated by elements $g$ of order greater than two with $\rk(g-1)=1$. It is exactly the diagonal group. Indeed a nontrivial letter permutation with difference rank one could only be a single transposition with scalar product one on it and trivial scalars elsewhere, of order two. The individual diagonal generators qualify. Taking the preimage of this subgroup recovers $K_1$.

Normalize $D$ in the recovered field. This gives the ordered product of curves and its polarization. Lemma~\ref{lem:curves} shows that the action on its coordinates, hence the forest by Lemma~\ref{lem:action}, is intrinsic.

\subsection{Separating labels when Jacobians vary or twist}
In the varying case the geometric elliptic factors of the ordered Albanese are intrinsic as images of rational central projectors after clearing denominators. Their $j$-invariants identify the corresponding base coordinates. If the modulus is constant and $s>1$, restriction to the absolute Galois group of $K_1$ has distinct independent characters in $W$. The eigenspaces give the elliptic subvarieties as the images of nonzero homomorphisms in their rational Hom lines. The independence of splitting covers from separate curves forces corresponding characters in any comparison to use the same base coordinate, after matching the bases. In fact two nontrivial characters pulled back from distinct coordinates cannot coincide on the compositum of the two covers.

Projection of the torsor to each elliptic factor now identifies the corresponding genus-one curve over the ordered field. Such an isomorphism descends in the sense of existence to the individual curve field. Spread out the isomorphism and its inverse on an open of the other curve factors over that field. Their complex points are dense even after this field extension, as is seen by expanding coefficients in a finite linearly independent set over $\C$. Specializing gives an isomorphism of the two generic curves. Thus the original surfaces are birational and the expanded label multiset is determined. Minimizing its multiplicity vector lexicographically again forces a unique uniform assignment with nonzero coefficient.

It remains to treat constant untwisted Jacobians. Here the product can mix elliptic coordinates by an integral group isomorphism, and a separate argument is necessary.

\section{Characters, pointed curves and constant torsors}\label{sec:monoid}
The following separation argument will also be used for the canonical marks of bielliptic surfaces. We allow a character to vanish on part of a monoid. This matters when the group completion forgets some of the labels already at the outset.

\begin{lemma}\label{lem:monoid}
Let $\calM$ be a commutative monoid and $L$ a finite set of elements such that distinct $x,y\in L$ cannot satisfy
\[
 x^n=y^n,\qquad x^{n+1}=y^{n+1}
\]
for any $n\ge1$. Every nonzero complex linear combination of $L$ in the monoid ring has nonzero evaluation under some multiplicative $\chi:\calM\to\C$, $\chi(1)=1$. In particular, none of its positive powers vanish.
\end{lemma}
\begin{proof}
For $x$ let $D_x$ consist of the divisors of its positive powers. This is a submonoid containing a product precisely when it contains both factors. Unequal such submonoids separate $x,y$ by an indicator, since mutual divisibility by powers would give equality. If $D_x=D_y$ and $x,y$ become equal in its group completion, $xu=yu$ for some $u$ in that submonoid. Multiplying by complements gives
\[
 x^{h+1}=x^h y,\qquad xy^\ell=y^{\ell+1}.
\]
In $x^{m-j}y^j$ one may successively replace an $x$ by $y$ for all $m\ge h+\ell+1$, using the first rule if $m-j\ge h+1$, otherwise the second. This contradicts the hypothesis. Choose a complex character nontrivial on the ratio in the group completion. Such a character on its cyclic subgroup extends since $\C^\times$ is divisible. Extend the resulting character on $D_x$ by zero outside. These characters separate the finite set. Their linear span on it is an algebra containing constants, hence all functions by interpolation. This proves the assertion.
\end{proof}

\subsection{Elliptic determinants}
We need two monoids of lists. In the first a term consists of an elliptic curve $E$ and a point $p\in E$. Isomorphic lists are those whose elliptic products are isomorphic by a group isomorphism identifying the unordered list of separately inserted points. In the second a term consists of a smooth projective curve $C$, a complex elliptic curve $E$ and a class $\xi\in H^1(\C(C),E)$ of an elliptic torsor. Match the curves by separate isomorphisms and allow an arbitrary group isomorphism of the elliptic products which identifies each separately inserted torsor class over its matched curve field. In each case use concatenation, the empty list being the unit. We may insist on matching the lengths of lists and on a bijection of positions.

\begin{lemma}\label{lem:det}
In either list monoid the singleton classes satisfy the hypothesis of Lemma~\ref{lem:monoid}.
\end{lemma}
\begin{proof}
First suppose the underlying elliptic curves have isomorphic powers in consecutive degrees. They are isogenous, by projecting the image of a factor to a nonzero coordinate. Without complex multiplication the Hom lattice is of rank one. A generator is an isogeny through which every product matrix factors coordinatewise. Invertibility forces this generator to have degree one.

With complex multiplication identify the lattices up to homothety with $I,I'$ in their common imaginary quadratic field. Their multiplier orders agree since an isomorphism of powers conjugates each rational scalar endomorphism to that same scalar, preserving integrality. Each lattice is invertible over this order. Indeed after scaling write $I=\Z+\Z\tau$ with primitive equation $a\tau^2+b\tau+c=0$, $a>0$. Direct multiplication gives multiplier order $O=\Z+\Z a\tau$, and
\[
 I\overline I=\Z+\Z\tau+\Z\bar\tau+\Z c/a=(1/a)O
\]
by primitivity. If $M_j$ represents a power isomorphism, the determinant lattice gives
\[
 \det(M_j)I^j=(I')^j,\qquad j=n,n+1 .
\]
Dividing the two ideal identities gives homothety. Thus we may identify the curves and write $O=\End(E)$ in both cases, allowing $O=\Z$.

Write $v,v'$ for the two points or torsor classes after identifying the base curves in the second case. In the latter case let $\Delta$ be the group acting by pullback under base automorphisms, and in the first take the trivial group. The action commutes with $O$. If $v=0$, then $v'=0$ by either list equality. Otherwise the annihilator ideals of $v,v'$ coincide by the comparison matrices and their inverses. Write $I_0$ for this ideal. After reordering coordinates to match positions, the matrices in $\operatorname{GL}_j(O)$ have off-diagonal entries in $I_0$, and their diagonal residues are units belonging to
\[
 U=\{u\in(O/I_0)^\times:\ uv\in\Delta v'\}.
\]
This set is a coset of the stabilizer of the orbit of $v$ since the actions commute. The two determinants are units of $O$ with residues in $U^n$ and $U^{n+1}$. Their ratio in the latter order over the former is a unit with residue in $U$. It identifies the singleton data.
\end{proof}

\subsection{Keeping one copy per orbit}
Return to the untwisted case of Section~\ref{sec:one}. For each label write $(C_i,E_i,\xi_i)$ for the data of the second monoid. These determine its birational class by the generic fibre. A comparison over the recovered ordered field identifies the constant products by an isomorphism $\Phi$ over $\C$, since homomorphisms of abelian varieties over an algebraically closed field do not enlarge after field extension. Equality of the total torsor classes implies equality for each inserted class separately. To verify this, represent the difference as a sum of classes over opens of the individual curves. The sum has a rational section on the product. Restrict that section to a general slice with all other coordinates fixed at complex points. The other torsors become trivial there and the required coordinate equality follows.

The group isomorphism $\Phi$ intertwines the permutation actions of the ordering group. The homomorphisms of base curves in Lemma~\ref{lem:curves} agree within an orbit after identifying the repeated copies, by equivariance. Identify the curve fields within one orbit and add their separate equalities. The resulting inserted class is the diagonal inclusion of one copy of the torsor into that orbit product. The fixed abelian variety is a product of these diagonals, and its inclusion splits by choosing one factor per orbit. It is therefore injective on $H^1$. Restricting $\Phi$ to the fixed abelian variety gives exactly an equivalence of the lists with one entry per orbit. Using a sum projection in place of the diagonal inclusion would introduce an unwanted multiple of the torsor.

Consequently we may send a surviving birational class to this reduced list in the integral monoid ring. For a forest $F$ the sum of all surviving terms maps to
\[
 \left(\sum_i c_i[(C_i,E_i,\xi_i)]\right)^{k(F)},
\]
where $i$ now ranges over allowed distinct labels. Every written position can be assigned any such label and contributes its coefficient once. For identical factors one can expand their product with an ordering to see that the ordinary multiplicities are correct. The displayed power is nonzero by Lemmas~\ref{lem:monoid} and \ref{lem:det}. Since the forest has already been recovered, this proves Theorem~\ref{thm:R} in Kodaira dimension one.

\section{Hilbert schemes in Kodaira dimension zero}\label{sec:zero}
From now on all labels have Kodaira dimension zero. By the classification the minimal surfaces are K3, Enriques, abelian or bielliptic. Their canonical bundles are torsion. Write $H_a(S)=\Hilb^a S$, including $H_1(S)=S$.

\subsection{Resolving the bottom permutations}
In each expansion replace every positive part immediately above a single input by the letter $H_a(S)$ of weight $a$ equal to that part. A bare leaf has weight one. An operation of order one is omitted. A surviving node of order at least two acts on a child of total weight at least two. The presentation has the form
\begin{equation}\label{eq:terminal}
 Y=\prod_{i\in I}H_{a_i}(S_i),\qquad Z=Y/G ,
\end{equation}
where $G$ is the remaining forest action. This uses the smooth crepant Hilbert--Chow resolution \cite{fogarty,gottsche}. In particular the letters have torsion canonical bundle.

At a fixed tuple a cycle of length $j$ on weight $a$ letters has age $a(j-1)$. A nonidentity element has age at least two. Indeed a permutation at a surviving node either moves at least two child blocks of weight at least two each, or acts inside the blocks and one applies induction. A product of separate actions cannot reduce the age. Thus $Z$ has terminal singularities and $K_Z$ is rationally linearly trivial by the finite map étale in codimension one.

Two birational models of the form \eqref{eq:terminal} agree on opens with complements of codimension at least two. On a common resolution the pullbacks of generators of a common trivial multiple of their canonical bundles are proportional, since the space of sections has dimension one. Each vanishes precisely on the divisors exceptional over its own model by terminality. Hence the exceptional divisors coincide. Removing the images of exceptional loci gives the assertion, or equivalently neither birational direction contracts a divisor. We use this argument also on smooth models with torsion canonical bundle.

\subsection{The splitting table}
A splitting cover means a connected finite étale cover which is a product of an abelian variety with simply connected irreducible nonflat factors in the Beauville--Bogomolov decomposition \cite{beau,gkp}. We allow a point as abelian part. We may make it Galois by refinement, since a further connected finite étale cover changes only the torus by isogeny. Write $V$ for the space of holomorphic one-forms on a splitting cover. A nonflat factor contributes its tangent projector and has no one-forms or vector fields. We need the following precise table.
\begin{equation}\label{eq:table}
\begin{array}{lll}
\toprule
 S&\dim V&\text{ranks of nonflat projectors}\\
\midrule
 \text{K3 or Enriques}&0&2a\\
 \text{abelian}&2&2a-2\quad(a>1)\\
 \text{bielliptic},\ a=1&2&\text{none}\\
 \text{bielliptic},\ a>1&1&2a-1\\
\bottomrule
\end{array}
\end{equation}
For abelian $a=1$ the nonflat list is empty. We give a proof to ensure that the ranks remain valid under arbitrary further covers, including those mixing torus coordinates.

\begin{lemma}\label{lem:forms}
Let $P(X;z)=\sum_p h^0(X,\Omega_X^p)z^p$. On a splitting cover of $H_a(S)$ its value is respectively
\[
 \sum_{j=0}^a z^{2j},\quad 1+z^{2a},\quad
 (1+z)^2\sum_{j=0}^{a-1}z^{2j},\quad
 (1+z)(1+z^{2a-1})
\]
for K3, Enriques, abelian and bielliptic surfaces.
\end{lemma}
\begin{proof}
Take the cyclic canonical cover $T\to S$ with deck group $C$, trivial for K3 and abelian surfaces. Then $T$ is K3 or abelian. In $C^a\rtimes\Sig_a$ put
\[
 H=\ker\big((c_1,\ldots,c_a,\tau)\mapsto\prod_i c_i\big).
\]
All point stabilizers on $T^a$ lie in $H$, by multiplying round the cycles and using freeness of $C$. Thus $T^a/H\to\Sym^a S$ is finite étale. Pull it back to $H_a(S)$, obtaining a connected cover since the generic algebra is a field.

The holomorphic forms of this cover are exactly the $H$-invariant forms on $T^a$. To justify descent, rational differential forms on a finite quotient in characteristic zero are the invariant rational forms by separability. On a smooth model a pole along a divisor would persist under pullback to a smooth model dominating it by a generically finite map. Indeed at the generic point take a uniformizer $x$ and lifts of separating residue coordinates. Above it write $x=u y^e$ with $u$ a unit. A polar coefficient involving $dx$ of pole order $q>0$ gives order $e-1-eq<0$ in the corresponding $dy$ coefficient. Once these coefficients are regular any remaining pole in residue directions persists. Apply this on a resolution of the rational map, where the original regular forms pull back regularly. Regularity in codimension one suffices, and conversely pullback of a regular form along a rational map of smooth projectives extends across the indeterminacy locus.

Every connected finite étale cover of $H_a(S)$ has forms injecting into this invariant space. Pull it back on the configuration open of $T^a$ and choose a component. By purity the component extends to a finite étale cover of $T^a$, since the forbidden coincidences have codimension two. It is trivial in the K3 case and an isogeny in the abelian case. In the latter case dominate it by multiplication by an integer on $T^a$, which still identifies all holomorphic forms by pullback. We now have a dominant rational map to the given cover. Every element of $C^a\rtimes\Sig_a$ fixing a point of $T^a$ has a finite-order lift with a fixed point on this further cover. For the torus take the chosen fixed point and a point over it as origins, and lift the linear part along multiplication. Its finite order follows also because a deck translation fixing a point is the identity.

The rational map to the given cover is invariant under such a lift. Its composite with the étale projection is invariant as a rational map. To handle indeterminacy at the fixed point, diagonalize the finite cyclic action on regular parameters by averaging eigenvector lifts. Write the eigenvalues as $\zeta^{d_i}$ with $\zeta$ primitive and $d_i>0$. Take the formal arc sending the parameters to $c_i u^{d_i}$ with algebraically independent $c_i$. Its generic point is generic by considering the terms of smallest weighted degree. The action sends $u$ to $\zeta u$. By properness the map extends on this arc. The two lifts agree at the closed point and lie over the same map, hence agree on the whole arc by the open and closed diagonal of the finite étale map. This proves invariance. Pure permutations and transpositions with paired entries $c,c^{-1}$ have fixed points. They generate $H$ because their products give the paired deck transformations. This proves the upper bound.

A splitting cover attains this maximum by passing to a common refinement with the first cover. On such a refinement holomorphic forms do not increase, since only the torus changes by isogeny.

For K3 the invariant forms are orbit sums of products of the two-form on subsets of the factors. For Enriques the paired involutions permit only the empty and full subsets. For an abelian surface, the two degree-one basis forms are odd and each may be selected at most once in a graded symmetric tensor. The degree-two form is even and unrestricted, as is the unit for padding. This gives the third polynomial by counting. For a bielliptic surface take forms $u,v$ on $T$ with $u$ invariant and $v$ of faithful cyclic character. Paired deck elements force either none or all of the $v_i$ to occur. In the first case the exterior powers on the $u_i$ have permutation invariants only in degrees zero and one, each of dimension one. In the second case the product of all $v_i$ contributes sign, so exterior duality gives degrees $a-1$ and $a$ in the $u_i$. This proves the last formula, also for $a=1$.
\end{proof}

The coefficient of $z$ gives the torus dimension. After removing the exterior algebra of that torus, $1+z^d$ for $d\ge2$ forces one nonflat factor because each would contribute a top form. For K3 and abelian surfaces the sum of the symplectic forms on the ordered surface product descends to a regular two-form on $H_a(S)$ by the same pole argument. Its top power is a nonzero section of a torsion bundle and is nowhere zero. On the splitting cover no mixed term can involve a nonflat factor, since it has no one-forms. Every nonflat factor therefore has a two-form, and the coefficient of $z^2$ after removing the torus gives exactly one when its dimension is positive. This proves \eqref{eq:table}.

\subsection{Equivariant comparison}
Choose a Galois splitting cover for each letter, identical on repeated copies, with individual groups $D_i$. The product maps to $Z$ with group
\[
 L=(\prod_i D_i)\rtimes G .
\]
For two birational presentations take the Galois compositum of these product fields over the common field of $Z$. Its group $J$ surjects onto both groups $L$. Normalizing the respective models in this field gives two smooth projective covers. Indeed above the common open where the covers are étale their compositum is a component of a fibre product of étale covers. The complements have codimension at least two upstairs by finiteness. Purity on the smooth splitting products now gives finite étale maps everywhere to those products. The two normalizations agree equivariantly in codimension one.

Consequently their spaces $V$ of one-forms, global vector fields and algebras of tangent endomorphisms coincide as $J$-objects, including the action of endomorphisms on vector fields. On a product splitting cover the latter algebra is a matrix algebra on the torus directions together with a scalar summand for each nonflat factor. Indeed nonflat irreducible holonomy gives only scalar parallel endomorphisms by Schur's lemma and holomorphic endomorphisms are parallel by the Bochner principle for the Ricci-flat metric \cite{beau,yau}. Mixed terms vanish by absence of vector fields and one-forms on the nonflat factors. Hence the primitive central idempotents annihilating every global vector field are exactly the individual nonflat projectors. This description also works with zero torus dimension. They are matched equivariantly with their ranks. The new torus may cover a product torus by a nondiagonal isogeny, but pullback still identifies its forms and tangent spaces with those on the original torus. The projectors are unchanged.

\section{Two arguments with the splitting table}\label{sec:abelian}
\subsection{Keeping split terms in a polynomial ring}
A reduced forest has letters of positive weights as leaves and may have a node $(m,F)$ except when $F$ consists of a single weight-one letter. A presentation \eqref{eq:terminal} always has this form. In an application we specify how much of each label to retain as a colour. If the ordered permutation action on the coloured letters is recovered in a birational comparison, Lemma~\ref{lem:action} identifies the reduced forest. Its monomial in independent reduced tree variables is therefore an additive test on the birational basis under consideration.

We allow a scalar multiplier on that monomial, the product of numbers $q_i$ attached to the original labels, taken once per orbit of letters. The product, rather than the individual numbers, must be intrinsic. For a product of expressions the multipliers multiply. An unsplit repetition of a child keeps its multiplier once, since the copies of each child orbit form a single orbit. If parts split, the multiplier is taken once for each orbit in each part. We will use this rule also with some $q_i=0$.

\begin{lemma}\label{lem:triangular}
Suppose all surviving assignments from a fixed subset of labels are retained, including every split, and the preceding test is well defined. Write $X_{a,i}$ for the letter variable of weight $a$ and colour of label $i$, permitting identifications at equal weights. Let
\begin{equation}\label{eq:direct}
 B(t)=\prod_i\left(1+q_i\sum_{a\ge1} X_{a,i}t^a\right)^{c_i}
      =1+\sum_{n\ge1} b_n t^n.
\end{equation}
If all $b_n$ are algebraically independent over $\C$, then the tested images of all source forests are linearly independent over $\C$.
\end{lemma}
\begin{proof}
The direct operations on the leaf have tested images $b_n$ by the binomial rule, since every positive part of size $a$ contributes a single letter. This includes $b_1$. Images of products multiply. We prove that the images of all other source trees are independent over the field of all letter variables. Induct on weight $N$. For a node $(m,F)$ of weight $N$ with $\wt(F)\ge2$, the part containing reduced tree variables of weight $N$ is exactly
\begin{equation}\label{eq:row}
 \sum_R [R]\mathcal I(F)\,(m,R).
\end{equation}
Here $\mathcal I$ denotes the tested image and $[R]$ extracts a reduced forest monomial coefficient. Indeed an unsplit term retains its coefficient and multiplier, and a split uses only variables of strictly smaller weight. No child monomial can be a single weight-one letter. This reasoning is linear in the unsplit term and works for negative coefficients, without applying a symmetric operation to a complex scalar.

For fixed $m$ the rows in \eqref{eq:row} are independent over $\C$ because the images of the smaller forests are linearly independent by induction and independence of the $b_n$. Different $m$ use disjoint columns. A nonzero maximal minor remains nonzero over the field of letters and all smaller reduced tree variables. The affine linear expressions with these rows are therefore independent over that field. This proves the induction and the statement for products.
\end{proof}

\subsection{Surfaces with irregularity zero}
If K3 or Enriques labels occur, select $V=0$ on the common cover. By \eqref{eq:table} this selects exactly their subsum with all its splits. Every splitting product is simply connected. Hence in the comparison each map from the compositum to a splitting product has degree one. Its nonflat projectors match the individual factors. The birational comparison between products is a product of birational comparisons after matching factors. Indeed the differential to one target factor vanishes along all other source directions. In characteristic zero its restriction to a general complementary slice is constant, so it factors rationally through the indicated factor. Applying this also to the inverse proves birationality.

The kernel of $J$ on the projectors is exactly the product of individual deck groups. Taking the invariant field on each factor under this kernel recovers its letter up to birational equivalence. Thus the coloured permutation action is known, with colours the birational classes of the $H_a(S_i)$. At weight one these distinguish the input labels. At higher weights coincidences are harmless.

Use Lemma~\ref{lem:triangular} with $q_i=1$. Put $U_i=1+\sum_{a\ge1}X_{a,i}t^a$ and let $\partial_j$ sum the partial derivatives over distinct letter variables of weight $j$, once each. Then
\[
 \partial_j B=t^j B\sum_i c_i/U_i .
\]
The linear form $b_1$ is nonzero. If $\sum c_i\ne0$, differentiation with $j=n$ kills every earlier coefficient and moves $b_n$. If $\sum c_i=0$ and $n\ge2$, take $j=n-1$. The earlier coefficients are again killed, and the derivative at order $n$ is $-b_1$. In characteristic zero an element algebraic over the field of the earlier coefficients would be killed by that derivation. This proves independence and finishes this case.

\subsection{Recognizing the other two types}
Assume the only remaining labels are abelian and bielliptic surfaces. If there are abelian labels, we can restrict to them. Require that no nonflat projector have odd rank and that no $g\in J$ fixing the nonflat projectors individually have $\rk((g-1)|_V)=1$. A higher bielliptic letter violates the first condition. For a bare bielliptic letter the canonical abelian cover has a deck transformation acting by a nontrivial scalar on one line of forms and trivially on the other. Lift it independently via $J\to L$ to violate the second condition. In a purely abelian presentation, $V$ is two copies of the permutation representation on letters, since the two one-forms of each letter already descend. Thus both conditions hold.

For clarity, the Albanese of $H_a(S)$ is $\Alb(S)$, with map the sum on cycles. Every map to an abelian variety pulls back to a symmetric rational map on $S^a$, extending to a morphism. Up to translation it is a sum of identical coordinate maps by the universal property of the Albanese and the product formula. Conversely these sums descend. This proves the assertion and the statement about descending forms.

In the purely abelian case the kernel of $J$ on $V$ is the kernel of the permutation action. Its invariant field is the field of the ordered product $Y$ with its $G$-action. The permutation character on the letters is half the character of $V$. The projectors of ranks $2a-2$ recover the characters on the letters at each $a>1$. Subtraction gives the character at $a=1$. This does not assert that an arbitrary permutation character determines a permutation set.

\subsection{Extremal abelian presentations}
First minimize $\dim V$. Every positive part at a node over a bare input contributes two dimensions, so such a node must be unsplit. Dimensions add in products, and at a higher repetition they are the sum over parts of their orders times the dimensions for the corresponding children. Induction shows that all choices at the minimum use minimizing children. Now maximize $|G|$. If $M$ is the greatest order for a minimizing child, a split into $j_1+\cdots+j_s=m$ gives order at most
\[
 M^m\prod_{h=1}^s j_h! .
\]
The value $M^m m!$ is attained by the unsplit repetition and exceeds every split value. This applies to higher nodes only, after the bottom ones have been collapsed. Thus the surviving presentations have no split anywhere.

The characters recovered above give the number of cycles of each length on each weight of letters for every group element. Indeed the fixed counts for powers satisfy $\#\mathrm{Fix}(g^n)=\sum_{d\mid n} d\,c_d(g)$. For each length-$j$ cycle on weight-$a$ letters insert the polynomial
$C_{\Sig_a}(x_j,x_{2j},\ldots)$, multiply over the cycles and average over $G$. By \eqref{eq:wreath} this restores the cycle index of the original forest, inserting the independent bottom permutations that had been resolved by Hilbert schemes. Proposition~\ref{prop:cycle} recovers the forest.

Finally $\Alb(Y)^{G,0}$, the identity component of the fixed part, is intrinsic under the equivariant birational comparison. It is the product of the diagonal abelian surfaces once per orbit. Sending the surviving terms to its isomorphism class in the integral monoid ring of complex abelian varieties gives their total as
\begin{equation}\label{eq:ab}
 \left(\sum_i c_i [S_i]\right)^{k(F)} .
\end{equation}
Here $[S_i]$ denotes an abelian variety with any choice of origin, well defined up to group isomorphism. Distinct birational labels give distinct such classes. By \cite[Proposition 4.4, Theorem 6.1 and Corollary 6.11]{ganz}, in characteristic zero over an algebraically closed field the classes of abelian varieties of dimension at most three are singletons for the separative congruence, and a nilpotent in the integral monoid ring must have coefficient sum zero on each congruence class. Applied to the sum inside \eqref{eq:ab}, this gives nonvanishing of every power. The low-dimensional input concerns the individual labels. It imposes no dimension restriction on the product. This proves the theorem in the presence of abelian labels.

\section{Bielliptic surfaces and their markings}\label{sec:bio}
It remains to treat a purely bielliptic signed sum. Write
\[
 S=(A\times F)/D,\qquad p:S\longrightarrow E=A/D,\qquad
 \pi:A\longrightarrow E ,
\]
where $A,F$ are elliptic, $D\subset A$ acts by translations on $A$ and faithfully by $\rho_d$ on $F$. Write $\chi$ for the character on a holomorphic differential of $F$. We use the classification in \cite[\S2 and Table 1]{ftvb}. In the following table $r$ is the order of the canonical bundle and $t$ the order of the torsion subgroup of $H_1(S,\Z)$, equivalently the order of the torsion in $H^2$.
\[
\begin{array}{crcc}
\toprule
 \text{type}&D&r&t\\
\midrule
 1&C_2&2&4\\
 2&C_2\times C_2&2&2\\
 3&C_4&4&2\\
 4&C_4\times C_2&4&1\\
 5&C_3&3&3\\
 6&C_3\times C_3&3&1\\
 7&C_6&6&1\\
\bottomrule
\end{array}
\]
The map $p$ is the Albanese map. Indeed it has connected fibres and the irregularity is one, so the homomorphism from the Albanese to $E$ is an isogeny with connected kernel. The character gives $L\in\Pic^0(E)$ with $K_S=p^*L$, of order $r$. We use a fixed convention for descent of eigenforms throughout. The cyclic cover from $L$ determines the corresponding lattice character, including its value, by the Kummer sequence with a fixed identification of roots of unity.

\subsection{Recovering an ordered product with individual marks}
In the common covering comparison each higher letter contributes one descending differential and one nonflat projector of rank $2a-1$. A bare letter contributes one descending and one extra line on its canonical cover. Let $V_0$ be the common fixed space of all $g\in J$ fixing every nonflat projector and having difference rank one on $V$, taking $V_0=V$ if there are none. Such elements cannot move a bare letter. A nontrivial permutation there has positive difference rank on the descending lines and also on the extra lines, even with scalars on the latter, since it moves their subspaces. The higher letters are fixed individually by their projectors. Independent canonical deck actions now show that $V_0$ is precisely the sum of descending lines.

The subgroup $J_0$ acting trivially on $V_0$ is the kernel on letters, so we recover $Y$ birationally and $G=J/J_0$ acting on it. The distinct characters of $J_0$ on $V/V_0$ identify the bare letters as a $G$-set. They are distinct because the individual deck groups act independently. The other letters are already identified by projectors. For each higher letter take the line of volume forms of the projected nonflat factor, obtained by taking global sections of the top exterior power of its projected cotangent bundle. This line exists on the splitting product and is unchanged on refinement. Its $J_0$-character equals that on the whole letter's volume since the one torus direction descends. For a bare letter the extra line gives the same information. All characters are matched under the comparison, with a common inverse convention if using inverse pullbacks.

These characters recover on $Y$ the individual pulled-back canonical bundles. Indeed on the common cover the corresponding volume lines trivialize those bundles, and their descent on the common open is prescribed by the character. Line bundles extend uniquely across codimension at least two on the smooth ordered product. On a letter the canonical bundle equals the pullback of $L$ by the Albanese sum. On distinct points this follows by taking the product of the surface volume forms and the addition law in $\Pic^0(E)$, with no permutation sign in even dimension. The identity extends because the quotient of the two bundles is torsion and supported on the single irreducible exceptional divisor of Hilbert--Chow for $a>1$. A nonzero multiple of that divisor cannot be numerically trivial by intersection with a high ample complete intersection curve. This proves recovery of the inserted marks in $\Pic^0(Y)$.

\subsection{Selecting a single type}
The order of each mark is known. Retain a fixed occurring order throughout. For $a\ge2$ the fundamental group of $H_a(S)$ is the abelianization of $\pi_1(S)$ \cite{beau}. One can see this directly. The ordered configuration open has fundamental group $\pi_1(S)^a$ by codimension two. On the unordered open the extension by $\Sig_a$ splits by choosing base points and permutation paths in a small ball of real dimension four. Meridians of the boundary divisor normally generate the kernel on passage to the Hilbert scheme by general position. A general meridian interchanges a pair in the ball by the transverse double-point model, so these relations kill the symmetric group. They identify the coordinate copies, which already commute across different positions. The resulting quotient is the abelianization, with the sum map giving its inverse. Here the boundary is irreducible with general point one double point and the remaining points distinct \cite{gottsche}.

It follows that the order of the torsion of $H_1(Y,\Z)$ is the product of the corresponding $t$'s, with one factor per letter. This is birationally intrinsic here since the comparison agrees in codimension one and removal of codimension two preserves fundamental groups on the smooth products. At fixed order $r$ there are at most two values of $t$. Knowing the letter count, we can select all letters with either one of these values by equality with its pure product. This selects the whole expansion of the corresponding subsum, including every split. In particular we need not compare a four-letter product of one type with a two-letter product of another by torsion alone.

\subsection{The marked base and the bare fibre}
Put
\[
 x(S)=(\Pic^0(E),L),\qquad y(S)=(F,B),
\]
where $B$ consists of translations on $F$ coming from $\ker\chi$. We use group isomorphism classes with the specified point or subgroup. On $\Alb(Y)^{G,0}$ take one inserted canonical mark per orbit by restriction to this fixed abelian variety. The latter is the product of the orbit diagonals. Restricting a single inserted point in the dual to a diagonal gives that point, with no orbit-size multiplier. Thus the first list monoid of Section~\ref{sec:monoid} records the product of $x(S)$ once per orbit.

For a bare letter of order two its individual canonical cover of $Y$ is intrinsic from the mark, by the Kummer sequence. Its Albanese is the product of the canonical abelian cover $X=(A\times F)/\ker\chi$ and the remaining Albanese factors. Let $\iota$ be the group involution induced by its deck transformation on this Albanese. The images $P=\im(1+\iota)$ and $Q=\im(1-\iota)$ give
\[
 (Q,P\cap Q)\simeq(F,B).
\]
In fact the group involution is $(1,-1)$ on the two directions of $X$, and the other Albanese factors are fixed. Both $A,F$ embed in $X$ since the translation kernel acts faithfully in either direction. Their intersection is exactly the identified translation subgroup. This recovers the bare colour $y(S)$ equivariantly.

\begin{lemma}\label{lem:classification}
At fixed type the pair $x(S),y(S)$ determines $S$. For $r>2$ the datum $x(S)$ alone suffices.
\end{lemma}
\begin{proof}
The pointed dual gives $E$ and the differential character on $\Lambda=\pi_1(E)$. The lattice $\Lambda_0$ of $A$ contains $r\Lambda$ by the exponent in the table and is contained in the kernel of the character. Modulo $r\Lambda$ that kernel is cyclic of order $r$ by surjectivity of the character. The index fixed by the type determines $\Lambda_0$ uniquely. A lift to $D$ of a generator of the character group image has order $r$ and splits the cyclic kernel. Choose the origin of $F$ so this lift fixes zero, possible since its linear part differs from one. Its action is then specified by its differential. The kernel translates by a subgroup fixed by this action.

For $r=2$ the subgroup is trivial or generated by the marked nonzero point of order two. For $r=3,4,6$ the elliptic curve with this linear action is determined by its complex lattice, respectively the hexagonal, square or hexagonal lattice up to homothety. Indeed the relevant cyclotomic rings are principal. The fixed subgroup has order $3,2,1$ respectively, by the norm of one minus the multiplier. A faithful kernel action is unique up to inversion. These data give the full quotient action and hence the surface.
\end{proof}

For $r>2$ choose by Lemmas~\ref{lem:monoid} and \ref{lem:det} a multiplicative character of the marked list monoid such that $C=\sum_i c_iq_i\ne0$, where $q_i$ is its value on $x(S_i)$. In Lemma~\ref{lem:triangular} keep just one letter variable $Z_j$ per weight. The coefficient $b_n$ is $CZ_n$ plus a polynomial in earlier variables. Thus freeness follows. The order-two case needs a stronger test. A nonzero combination of distinct pairs can have zero sum separately at every pointed base and separately at every fibre. We next recover the full pair on each letter of weight two.

\begin{example}\label{ex:sign}
Take two nonisomorphic elliptic curves $E_1,E_2$ with nonzero two-torsion marks on their duals and form the corresponding connected double covers $A_i\to E_i$. Choose two nonisomorphic elliptic fibres $F_1,F_2$. Write $S_{ij}$ for the type-one surface with that double cover and that fibre, using inversion on the fibre. The four surfaces are distinct by their Albanese and its general fibre. Set
\[
 b=e_{S_{11}}-e_{S_{12}}-e_{S_{21}}+e_{S_{22}}.
\]
Counting the bases or the bare fibres alone gives zero. With a character taking values $q_1,q_2$ on the pointed bases, the first coefficient in the test of Lemma~\ref{lem:triangular} becomes
\[
 (q_1-q_2)(X_{F_1}-X_{F_2}).
\]
If $q_1=-q_2\ne0$ and all square letters are given the same colour, then the coefficient of order two in the logarithm of that test series vanishes. Such values are possible, for example with nonisogenous bases by taking $(-1)$ to the multiplicity of the first isogeny class. Indeed that multiplicity adds under products, by complete reducibility. The square term with four distinct colours instead contains
\[
 q_1(Y_{11}-Y_{12})-q_2(Y_{21}-Y_{22}).
\]
Thus it is useful to recognize a square inside an arbitrary product. Recognizing the Albanese of an isolated Hilbert scheme would give less information.
\end{example}

\section{The Albanese fibre of a Hilbert square}\label{sec:square}
In this and the next two sections fix type one or type two. To avoid confusion with the Grothendieck ring denote the Albanese fibre of the Hilbert square by $P_S$. In type one write $D=\langle a\rangle$ and $\rho_a(u)=-u$. In type two take
\[
 D=A[2]=\langle a,b\rangle,\qquad
 \rho_a(u)=-u,\qquad \rho_b(u)=u+f,\quad 0\ne f\in F[2].
\]
In either case write $\epsilon_d=\chi(d)$ and
$\Gamma=\{t\in A:2t\in D\}$. Our objective is the following statement about products, where recovering an individual Albanese coordinate of a product directly would require unjustified cancellation.

\begin{prop}\label{prop:square}
In a birational comparison of presentations \eqref{eq:terminal} of the selected type, the matching of weight-two letters preserves the isomorphism class of their surfaces.
\end{prop}

\subsection{Translation kernels on the ordered product}
Let $P_j$ be the zero fibre of $H_j(S)\to E$. Translation by $t\in A$ acts on this base by $j\pi(t)$. Pullback by the isogeny $j\pi:A\to E$ thus gives $A\times P_j$ by translation. The fibres are smooth with torsion canonical bundle. They are connected, since a nontrivial étale Stein factor would be an isogeny onto $E$ after choosing origins. The universal property of the Albanese would give a section of that isogeny, which is impossible in degree greater than one. The Stein factor is étale since after the isogeny the family is a product.

The product of the groups $A_i$ acts faithfully on $Y$. A translation acting trivially on $S$ would lie in $D$ and have trivial fibre action. An automorphism trivial on $H_j(S)$ fixes every general unordered tuple, hence every point by varying the other entries. These actions span all global vector fields, since each higher letter has at most one independent field by \eqref{eq:table} and each bare letter has one by taking invariants. Vector fields on a product split since the factors are projective and connected.

A birational identification of two ordered products is an isomorphism in codimension one, hence matches their spaces of vector fields and intertwines the two translation actions through a group isomorphism. For detail, the flows of corresponding fields agree for small complex times on an open neighbourhood where the birational map is regular and invertible. This is equality of rational maps, so subdivision gives equality for arbitrary times. Exponentials onto the complex tori are surjective and faithfulness on both sides identifies their period lattices. The resulting group isomorphism matches the kernels of the actions on the Albanese bases, since the induced map of Albanese varieties is affine with linear part a group isomorphism.

On the general Albanese fibre the comparison is therefore a birational identification of products of the $P_j$, equivariant for these finite kernels. Each higher factor's vertical projector descends from $A\times P_j$ to $H_j(S)$, because the changes of trivialization act by translations and fixed fibre automorphisms. On a common splitting cover it equals the nonflat projector of rank $2j-1$. The Albanese map there factors through the one-dimensional torus by an isogeny up to translation, and the horizontal direction is spanned by a vector field. The kernel distribution is the nonflat summand. This proves that the individual vertical projectors match even though the horizontal coordinates might mix.

As in the irregularity-zero case the differential now forces the rational map to a matched higher factor to depend only on that source factor. Indeed on a general fibre it has zero differential on the complementary vertical directions, including those of the bare elliptic fibres. Applying the argument to the inverse gives birationality on each such factor. Identify general fibres with zero fibres by translations, which commute with the finite kernels. For a square letter we thus obtain a birational map of $P_S$ intertwining the images of $\Gamma$. This group acts faithfully. On pairs with general distinct bases an element acting trivially must lie in $D$, and its action on both fibre coordinates then forces it to be zero. In particular $D=2\Gamma$ is intrinsic to the matched action.

\subsection{The threefold and its middle cohomology}
For the remainder of the square argument put $P=P_S$. On
$T=A\times F\times F$ use the transformations
\[
 c_d(x,u,v)=(x+d,\rho_d u,\rho_d v),\qquad
 s(x,u,v)=(-x,v,u).
\]
They commute because $D$ has exponent two. The symmetric-product model of $P$ is their quotient. Lift the bases of an ordered pair to $x,-x$ and note that the remaining ambiguity is exactly the simultaneous $c_d$. The fixed curves of $c_ds$ are
\begin{equation}\label{eq:fixed}
 2x=d,\qquad v=\rho_d u .
\end{equation}
They are disjoint, four for each $d$, and descend to four copies of $F$ in either type. Indeed $D$ acts freely on the choices of $x$, and the swap adds no further identifications on these components modulo $D$.

Blowing up these curves on $T$ and taking the quotient gives $P$. The Hilbert square is the quotient of the blow-up of the ordered square along the diagonal by the lifted swap \cite[\S2]{kr}. Restriction to the sum fibre commutes with the blow-up since the sum on the diagonal is twice the smooth Albanese map and the intersection is transverse. The simultaneous lifts are étale and give exactly \eqref{eq:fixed}. Each exceptional divisor downstairs is ruled over its copy of $F$ with normal degree $-2$ along a ruling. The stabilizer acts by negation in two normal coordinates. After blowing up it fixes the exceptional divisor and squares a transverse parameter on taking the quotient. This doubles the normal degree.

For $t\in\Gamma$ the action on this presentation lifts to
\begin{equation}\label{eq:trans}
 (x,u,v)\longmapsto(x+t,u,\rho_{2t}v),
\end{equation}
as one sees by resetting the second lifted base to $-x-t$. For $d\in D$ this is translation on the first coordinate only. Denote it on $P$ by $\tau_d$. It acts trivially on the ambient cohomology from $T$. On each exceptional base curve, returning to the same lift by $c_d$, it acts by $\rho_d$.

By the rational blow-up formula and finite group invariants, the minus space of $\tau_a$ on $H^3(P,\Q)$ is exactly the sum of the four exceptional copies of $H^1(F,\Q)(-1)$. The stabilizer of each upstairs curve acts trivially there and the simultaneous deck group permutes the copies over it. The subgroup of $D$ acting trivially on $H^3(P,\Q)$ is precisely $\ker\chi$. These facts are intrinsic by the following integral observation.

\begin{lemma}\label{lem:graph}
A birational map between smooth projective threefolds of torsion canonical class induces via the graph an integral Hodge isometry on $H^3$ modulo torsion, compatible with intertwined automorphisms.
\end{lemma}
\begin{proof}
On the common open with complements of codimension at least two the graph and its transpose induce inverse identifications. Restriction to this open is injective on integral third cohomology. Indeed the group in degree three with supports in the omitted set is, by duality, homology in degree three of a compact set of real dimension at most two, and vanishes. Thus the graph and transpose are inverse even before removing torsion. They are adjoints for cup product by the projection formula and Hodge maps by algebraicity \cite{fulton,voisin}. The same restriction argument gives equivariance.
\end{proof}

\subsection{The type-one fibre}
Let $W=H^1(F,\Z)$ with its unimodular alternating pairing. The exceptional Gysin images, using pullback from their bases, give the lattice
$L_0=W(-1)^4$ with form the orthogonal sum of $-2$ times the elliptic pairings, by the normal degree. Inside integral third cohomology modulo torsion, let $L$ be the intersection with its rational span, the rational minus space. Integrality gives $L_0\subseteq L\subseteq\frac12 L_0$. We determine enough of this possible enlargement to recover the elliptic curve from $L$.

Vary the fibre elliptic curve with origin, keeping $(A,a)$ fixed. On the upper half-plane the blow-ups along the disjoint smooth families of curves and the quotients form a smooth proper family, by the local normal-coordinate calculation. The Gysin maps and the involution are maps of the corresponding local systems. Hence $L/L_0$ is constant under parallel transport and is invariant under changing the lattice basis of $F$ by $\operatorname{SL}_2(\Z)$. This action is simultaneous on the four copies, whose labels depend only on $A,a$. Modulo two the span as an algebra of these changes is the full matrix algebra, since subtracting the identity from the elementary shears gives both off-diagonal matrix units. Applying the matrix units to an invariant subspace yields
\[
 L/L_0=U\otimes_{\F_2}(W/2W)\ \subseteq\ (W/2W)^4
\]
for some $U\subseteq\F_2^4$. Integrality of the pairing of half-vectors implies that $U$ is self-orthogonal for the ordinary dot product. Moreover $\Gamma$ permutes the four curves transitively via $E[2]$, and changes of lift act by signs on $W$. Thus $U$ is invariant under a transitive permutation group.

There are three possibilities up to permutation. If $U=0$, we have the original lattice. If $\dim U=1$, its generator is the all-ones vector by transitivity. If $\dim U=2$, then $U=U^\perp$ and the all-ones vector belongs to it since all weights are even. A second generator has weight two. Thus $U$ is spanned by the indicators of two disjoint pairs. No larger dimension is possible. The determinant of the pairing on $L$ recovers the index via the identity $|\det L_0|=[L:L_0]^2|\det L|$, so the dimensions agree under an isometry.

In the first and third cases the enlarged lattice is an orthogonal sum of four copies of $W(-1)$ with a common scale. In the third case use the half-sum and half-difference on each pair, giving scale $-1$ instead of $-2$. A Hodge isometry between two such sums is a matrix of integral Hodge maps between the two elliptic lattices after removing the common Tate twist. In each column the determinants of the entries sum to one by the pairing identity. Each nonzero entry comes from an elliptic isogeny and its determinant is the positive degree, by the complex lattice description. Hence one obtains an elliptic isomorphism.

In the middle case write $M_{ij}$ for the rational Hodge entries of the isometry in the original four coordinates. The $2M_{ij}$ are integral. In a fixed column their reductions modulo two are identical by the all-ones condition on the target, and their determinants sum to four. If one reduction is nonzero then all four entries are nonzero and all have degree one. Otherwise the $M_{ij}$ in this column are integral and their determinants sum to one. Again an elliptic isomorphism follows. This proves recovery of $y(S)$ in type one. The monodromy argument used the full family with no marked translation on $F$, which explains why the next case needs a different lattice.

\section{The translation subgroup in type two}\label{sec:second}
In type two a fibre isomorphism without its specified translation point would be insufficient. We use a further quotient to obtain a lattice which detects the corresponding connected double cover.

\subsection{A second resolution}
The involution $\tau_b$ is recognized as the unique nonidentity element in $2\Gamma$ acting trivially on rational third cohomology. Modulo $c_b$ it acts by simultaneous translation by $(f,f)$ in the fibre coordinates. It has no fixed points on the old exceptional divisors since it acts freely on their bases. Off them its fixed curves are given by
\[
 2x=d,\qquad v=\rho_d(u)+f .
\]
Indeed equality modulo the group requires a swap, and these equations are exactly the condition after such a swap. They are disjoint from the old curves.

First divide $T$ by the free simultaneous translation, obtaining $A\times B$ with $B=(F\times F)/\langle(f,f)\rangle$. The fibre part of $c_d$ becomes the scalar $\epsilon_d$. For each $2x=d$ the fixed locus of $c_ds$ now has two components
\[
 v=\epsilon_d u+\delta,\qquad \delta=0,f
\]
on the covering fibre, each giving a copy of $F'=F/\langle f\rangle$ on $B$. Which component is old depends on the translation in $\rho_d$. The four choices of $x$ for each $d$ are identified freely by the $c_{d'}$.

Blow up these curves on $A\times B$ and take the remaining quotient, giving a smooth threefold $P'$. Equivalently this resolves $P/\langle\tau_b\rangle$ at the four new curves. The same local normal calculation gives degree $-2$ on every exceptional ruling. The volume form on $A\times B$ is invariant, since the swap also negates the base direction and the other linear actions have determinant one. It descends without zeros on the resolution. In normal coordinates $u,v$ with $v=ut$, the form $du\wedge dv=u\,du\wedge dt$ is half the pullback of $d(u^2)\wedge dt$ downstairs. Thus Lemma~\ref{lem:graph} applies to $P'$ too.

The involution induced by $\tau_a$ has minus space on $H^3(P',\Q)$ precisely the sum from the eight exceptional curves. It acts by inversion on each exceptional base and trivially on ambient cohomology. The sum of the four old summands is intrinsic. In fact for the quotient rational map $P\dashrightarrow P'$ graph pullback kills the new summands and is injective on the old ones. Off the new fixed curves this is the ordinary pullback of a finite étale map onto the complement of the new exceptional divisors. It kills the missing divisor classes there, and on the old bases it is induced by $F\to F'$. The four old Gysin images remain independent on $P$ by their pairings and restriction is injective in degree three. Hence on the minus space the new sum is the kernel and the old sum its orthogonal complement.

Under a comparison of two such threefolds the quotient maps induce birational maps of the $P'$'s. Their pullbacks commute in this diagram in degree three. Remove the indeterminacy and exceptional sets of the birational identifications and the new fixed curves from the source, and also the inverse images of the omitted codimension-two sets downstairs. The latter still have codimension at least two off the fixed curves by finiteness there. The maps commute on this open, and injectivity of restriction gives the assertion. Thus the old rational summand and its integral saturation are preserved.

\subsection{The saturated old lattice}
Put $W=H^1(F',\Z)$ and let $\eta\in W/2W$ be the nonzero character defining $F\to F'$. With the same Gysin convention put $L_0=W(-1)^4$ for the old lattice and let $L$ be its saturation in integral third cohomology modulo torsion. As before $L\subseteq\frac12L_0$.

\begin{lemma}\label{lem:residue}
Under the identification $(\frac12L_0)/L_0=(W/2W)^4$,
\[
 L/L_0=\langle(\eta,\eta,\eta,\eta)\rangle.
\]
\end{lemma}
\begin{proof}
Remove all eight exceptional divisors from $P'$ and call the complement $U$. A rational sum of old Gysin classes comes from integral cohomology precisely when it vanishes in $H^3(P',\Q/\Z)$ by the coefficient sequence. The localization sequence and Thom isomorphism therefore ask whether the coefficients modulo integers on the old bases, extended by zero on the new bases, occur as residues under
\begin{equation}\label{eq:residue}
 H^2(U,\Q/\Z)\longrightarrow
        \bigoplus_{\text{eight curves}} H^1(F',\Q/\Z).
\end{equation}
The first cohomology of each ruled divisor is that of its base. On a base loop the residue is evaluation on the torus swept out by a normal meridian along the loop. This is the circle integration description of the boundary map in the Thom sequence.

Let $\Lambda$ be the lattice of $F$ with basis $e,g$ chosen so $f=e/2\bmod\Lambda$. Write
\[
 D_+=(e/2,e/2),\quad D_-=(e/2,-e/2),\qquad
 M=(\Lambda\oplus\Lambda)+\Z D_+ .
\]
The lattice $M$ of $B$ has basis $D_+,D_-,(g,0),(0,g)$, while $\Lambda'=\Z(e/2)+\Z g$ is the lattice of $F'$. The character $\eta$ vanishes on $\Lambda$ and detects $e/2$. Write $\Lambda_E$ for the lattice of $E$ containing the lattice of $A$, with quotient $D$.

The universal cover of $U$ is the vector space covering $A\times B$ with the preimages of all fixed curves removed. This complement of a locally finite family of complex affine lines in complex dimension three is simply connected and has zero second homotopy group. Discs of real dimensions two and three bounding spheres in the ambient space may be moved off the lines relative to their boundaries by general position. The action away from the removed lines is free and its group of lifts is
\begin{equation}\label{eq:deck}
 \Pi=M\rtimes(\Lambda_E\rtimes\langle r_0\rangle).
\end{equation}
Here $\lambda\in\Lambda_E$ translates the first coordinate by $\lambda$ and acts on the other two by $\epsilon_{\bar\lambda}$, and $r_0$ negates the first coordinate and swaps the other two. The explicit action on $A\times B$ gives these lifts, with $\bar\lambda$ the image in $D$. Thus $H^2(U,\Q/\Z)$ agrees with degree-two group cohomology of $\Pi$, since a classifying space is obtained by attaching cells in dimensions at least four.

Represent such a class by a central extension by $\Q/\Z$ \cite{brown}. On the torus of two commuting loops the value is the commutator of their lifts, with consistent choice of orientation. Indeed for a cocycle $c$ the two triangles give $c(u,v)-c(v,u)$. For each $d$ choose $\lambda$ over it, set $\epsilon=\epsilon_d$ and put $\gamma=\lambda r_0$. At $x=\lambda/2$ the two meridians are represented by
\[
 \gamma,\qquad D_{-\epsilon}\gamma .
\]
The first fixes the vector diagonal of sign $\epsilon$, the second a parallel line with $v-\epsilon u=f$ modulo $\Lambda$. The normal quotient is the square of the transverse coordinate in the blow-up, so one meridian lifts to a half-turn with that stabilizer. On either line the loop $t\in\Lambda'$ is represented by
$h_t=(t,\epsilon t)\in M$. This translation has identity linear part, so a constant transverse direction suffices along the loop. It commutes with each meridian. These are precisely the pairs giving \eqref{eq:residue}.

For $t\in\Lambda$, write $h_t=UV$ in multiplicative notation with $U=(t,0)$ and $V=(0,\epsilon t)$. Both meridians exchange $U,V$ by conjugation and square to one. In a central extension they interchange chosen lifts with inverse central corrections, since their lifted squares are central. Their commutators with a lift of $UV$ are therefore both the commutator of lifts of $V,U$. The two residues agree on $\Lambda$. If the new residues vanish, each old residue factors through $\Lambda'/\Lambda$.

For $t=e/2$ we have $h_t=D_\epsilon$. The difference of the residues is the commutator of lifts of $D_{-\epsilon}$ and $D_\epsilon$, up to orientation. Up to sign this is independent of $d$. With all new residues zero the old values have order dividing two, so signs have no effect. This gives the upper inclusion in the assertion.

To see the reverse inclusion let $u_+,u_-:\Pi\to\F_2$ record the parities of the two $D_\pm$ coordinates of the $M$ component. Scalar and swap preserve those parities separately. Let $v$ be the parity of $r_0$ and let $w$ be the coefficient of $b$ in the $D$ component of $\lambda$ in \eqref{eq:deck}. These are homomorphisms, since negation on $\Lambda_E$ acts trivially on $D$. With $\F_2$ embedded additively as the elements of order dividing two in $\Q/\Z$, use the cocycle
\begin{align*}
 c(\alpha,\beta)=\tfrac12\big(&u_+(\alpha)u_-(\beta)\\
        &+(v(\alpha)+w(\alpha))(u_+(\beta)+u_-(\beta))\big).
\end{align*}
Bilinearity in the characters proves the cocycle identity. For $t\in\Lambda$ it gives zero on the indicated tori, since both parities of $h_t$ vanish. At $t=e/2$ the residue of $\gamma$ is $(1+w(\gamma))/2$ modulo integers and that of $D_{-\epsilon}\gamma$ differs by $1/2$. The displacement in $\rho_d$ is exactly $w(\gamma)f$. Thus the old component always has residue $1/2$, the new one zero. This realizes precisely the stated vector.
\end{proof}

\subsection{Reading the marked fibre}
Compare two such lattices and put hats on target data. The Hodge isometry has rational block entries $M_{ij}:W_\Q\to\widehat W_\Q$ after the Tate twist is removed. By Lemma~\ref{lem:residue}, $2M_{ij}$ is integral and the four doubled maps in a column reduce to the same map modulo two with image in the line of $\widehat\eta$. Their determinants sum to four by the pairing. A nonzero common reduction would be of rank one, so every doubled entry would be nonzero of positive even determinant. The sum would be at least eight. Hence the original entries are integral. Their determinants add to one in each column. Each column thus has exactly one nonzero entry, an elliptic isomorphism, and invertibility gives a permutation of the factors. The lattice description forces each of these isomorphisms on cohomology to carry $\eta$ to $\widehat\eta$. Consequently the connected double covers and their deck translations are identified. This recovers the marked fibre $(F,\langle f\rangle)$.

\section{The pointed base from the same threefold}\label{sec:base}
We return to both order-two types and use $P$ before the extra quotient of Section~\ref{sec:second}. The group $\Gamma$ and its subgroup $D=2\Gamma$ are known on this factor. Inside $D$ we know $\ker\chi$ by the action on third cohomology. Consider the subgroup
\begin{equation}\label{eq:half}
 \mathcal L=\{\pi(t):t\in\Gamma,\ 2t\in\ker\chi\}\subset E[2] .
\end{equation}
This is a line over $\F_2$ and determines the canonical mark $L$ on the dual. Indeed the character on the lattice of $E$ for the double cover $A/\ker\chi\to E$ factors through $\Lambda_E/2\Lambda_E$. Sending a period to its half modulo $\Lambda_E$ identifies the kernel with \eqref{eq:half}. A nontrivial sign character is determined by its kernel. We must recover this particular line under a particular elliptic isomorphism. Knowing the abstract groups separately would not suffice.

\subsection{An integral invariant lattice}
Let $Z_S\subset P\times S$ be the restricted universal family of the Hilbert square. The integral Gysin map
\[
 p_*:H^3(S,\Z)/\tors\longrightarrow H^1(E,\Z)
\]
is an isomorphism up to Tate twist by Poincaré duality, since $p^*$ is an isomorphism on integral first cohomology. The latter follows from Albanese duality or from the surjection on fundamental groups for the smooth fibration with connected fibres together with irregularity one. Form the correspondence map
\begin{equation}\label{eq:iota}
 \iota= Z_S^*(p_*)^{-1}:H^1(E,\Z)(-1)
                \longrightarrow H^3(P,\Z)/\tors.
\end{equation}

\begin{lemma}
The map \eqref{eq:iota} identifies its source with the full $\Gamma$-invariant lattice and pulls the pairing back to the negative of the elliptic cup pairing.
\end{lemma}
\begin{proof}
The exceptional summands are negated by $\tau_a$. In the ambient cohomology of $T=A\times F^2$ the simultaneous deck transformations require an even number of degree-one fibre factors. An element of $\Gamma$ with $\chi(2t)=-1$ eliminates the term with one degree-one factor on each fibre by \eqref{eq:trans}. The swap negates $H^1(A)$ and interchanges the fibre area generators $\omega_1,\omega_2$ of integral one. Hence the invariant rational space is
\[
 H^1(A,\Q)(\omega_1-\omega_2).
\]
The universal correspondence is equivariant and connected translations on $S$ act trivially on cohomology. Thus its image has no exceptional part. On the distinct-points open the correspondence sums the evaluations at the two points. The pullback of $(p_*)^{-1}\alpha$ to $A\times F$ equals $\pi^*\alpha$ times the fibre area class by base change for integration and the sign action. The two bases $x,-x$ therefore give
$\pi^*\alpha(\omega_1-\omega_2)$. This determines the ambient class because removing the fixed curves from $T$ is injective on third cohomology.

Integrating on the blow-up and dividing by the degree $2|D|$ gives
\[
 \langle\iota\alpha,\iota\beta\rangle
 =\frac{-2}{2|D|}\int_A\pi^*\alpha\smile\pi^*\beta
 =-\int_E\alpha\smile\beta .
\]
This form is unimodular. An element of the integral invariant lattice lies in its rational span and pairs integrally with the displayed image. Self-duality forces membership in that image.
\end{proof}

\subsection{Incidence divisors and half-periods}
Use hats for a second surface, and let $\varphi:P\dashrightarrow\widehat P$ be the equivariant birational map with group identification $\delta:\Gamma\to\widehat\Gamma$. By Lemma~\ref{lem:graph} and the preceding calculation, the Hodge isometry
$\iota^{-1}\varphi^*\widehat\iota$ is induced by an elliptic isomorphism
$\lambda:E\to\widehat E$. We show that it carries \eqref{eq:half} to the corresponding line.

For $\pi(x)\notin E[2]$ and $v\in F$ take the curve
\[
 C_{x,v}=\{\{[x,u],[-x,v]\}:u\in F\}\subset P ,
\]
and close this family to a cycle $\mathcal C$ on $(A\times F)\times P$. By \eqref{eq:trans}, $t$ sends this curve to $C_{x+t,\rho_{2t}v}$. Compose $\mathcal C$, the graph of $\varphi$ and the universal correspondence $Z_{\widehat S}$. This gives a codimension-one class on $(A\times F)\times\widehat S$ by integral intersection and proper pushforward on smooth projectives \cite{fulton}. Let $M_{x,v}$ be the restriction of the associated line bundle to $\widehat S$. The closure, graph and universal cycles are equivariant, so in the Picard group
\begin{equation}\label{eq:equiv}
 M_{x+t,\rho_{2t}v}=(T_{\delta(t)})_* M_{x,v},
\end{equation}
where $T_z$ denotes translation by $z\in\widehat A$ on $\widehat S$. Working with the family correspondence avoids a choice of strict transform for exceptional individual curves.

We claim that for a fixed $(x_0,v_0)$ the variation is
\begin{equation}\label{eq:variation}
 M_{x,v}M_{x_0,v_0}^{-1}
  =\widehat p^{\,*}\OO_{\widehat E}
       \big([\lambda\pi(x)]-[\lambda\pi(x_0)]\big).
\end{equation}
To verify the coefficient in this formula, compose the unprimed family first with its own universal cycle. At a general parameter the resulting divisor on $S$ is exactly the fibre over $\pi(x)$. The varying point contributes that fibre with degree one, and the constant point has zero pushforward as a one-cycle. On the open of distinct bases this also holds as a family by the two disjoint sections of the pulled-back universal family. Consequently $\mathcal C^*\iota$ is pullback on first cohomology by $(x,v)\mapsto\pi(x)$, since restriction to that parameter open is injective on first cohomology. In the hatted composition the map from $H^3(\widehat S)$ to $H^1(A\times F)$ is
\[
 \mathcal C^*\varphi^* Z_{\widehat S}^*
     =\mathcal C^*\iota\,\lambda^*\widehat p_* ,
\]
which is exactly the map of the divisor family of fibres over $\lambda\pi(x)$.

Poincaré duality gives equality of the mixed $H^1\otimes H^1$ components of the Chern classes integrally, since these groups are free. Take the quotient of the two line bundles and normalize by its restrictions to a slice of each factor. The remaining pure components vanish too, including any torsion component on the surface, by the integral Künneth formula since the parameter space is a torus. The normalized bundle is in $\Pic^0$ of the product. This is the product of the connected Picard varieties, so the trivial restrictions to the two slices make it trivial. This proves \eqref{eq:variation}.

Identify $\widehat E$ with its dual by $q\mapsto\OO([q]-[0])$. For one fixed $M=M_{x,v}$ define a homomorphism
\[
 \phi_M:\widehat A\to\widehat E,\qquad
 \widehat p^{\,*}\phi_M(z)=(T_z)_*M\,M^{-1}.
\]
Connectedness gives an algebraically trivial ratio and translations act trivially on $\Pic^0(\widehat S)=\widehat p^{\,*}\Pic^0(\widehat E)$, proving the homomorphism assertion. Equations \eqref{eq:equiv} and \eqref{eq:variation} give
\begin{equation}\label{eq:phi}
 \lambda\pi(t)=\phi_M(\delta(t))\qquad(t\in\Gamma).
\end{equation}

Let $k$ be the degree of the pullback of $M$ on a horizontal slice of $\widehat A\times\widehat F$. Restricting the ratio to that slice gives
\[
 (\widehat\pi)^\vee\phi_M=[k]_{\widehat A},
\]
by the degree-$k$ translation formula on an elliptic curve, with pushforward of divisors as in \eqref{eq:equiv}. In type one choose a fixed point of inversion on $\widehat F$. The resulting slice maps to the surface through $\widehat\pi$, so $k$ is even. As $(\widehat\pi)^\vee\widehat\pi=[2]$, we obtain $\phi_M=(k/2)\widehat\pi$ by connectedness. Its image on $\widehat\Gamma$ is all of $\widehat E[2]$ by \eqref{eq:phi}, forcing $k/2$ odd.

In type two use the unique identification of $\widehat E$ with $\widehat A$ making $\widehat\pi=[2]$. Thus $2\phi_M=[k]$. Evaluating on two-torsion shows $k$ even, so $\phi_M=[k/2]$. Here $\widehat\Gamma=\widehat A[4]$ and its image is the full two-torsion, forcing $k/2\equiv2\bmod4$. In either case $\phi_M$ agrees with $\widehat\pi$ on $\widehat\Gamma$. This proves
\[
 \lambda\pi(t)=\widehat\pi(\delta(t)) .
\]
As $\delta$ matches the subgroups $\ker\chi$ of the double subgroups, \eqref{eq:half} gives the pointed base. Together with the marked fibres recovered in Sections~\ref{sec:square} and \ref{sec:second}, Lemma~\ref{lem:classification} proves Proposition~\ref{prop:square}.

\section{Completing the signed argument}\label{sec:finish}
\subsection{Independence at canonical order two}
Consider the selected type-one or type-two list. The pairs $(x_i,y_i)$ of pointed bases and marked fibres are distinct by Lemma~\ref{lem:classification}. Choose a fibre colour with nonempty coefficient list and apply Lemmas~\ref{lem:monoid} and \ref{lem:det} to its distinct pointed bases. This gives one character on the marked list monoid whose values $q_i$ on the entire input satisfy
\[
 A=\sum_i c_i q_i X_{y_i}\ne0 .
\]
The $X_y$ are independent bare variables. By Proposition~\ref{prop:square} we can use a separate weight-two variable $Y_i$ for every surface. For each $j\ge3$ use only one variable $Z_j$. All these colours are preserved by the matching of letters, and the orbit multiplier is intrinsic by the diagonal restriction of marks in Section~\ref{sec:bio}. We may thus apply Lemma~\ref{lem:triangular} with
\begin{equation}\label{eq:finalB}
 B(t)=\prod_i
 \left(1+q_i X_{y_i}t+q_i Y_i t^2+q_i\sum_{j\ge3}Z_j t^j\right)^{c_i}.
\end{equation}

Write $\ell_n=[t^n]\log B(t)$, an invertible triangular change from the $b_n$. Put $C=\sum_i c_iq_i$ and $D=\sum_i c_iq_i^2 X_{y_i}$. The first two logarithmic coefficients are
\[
 \ell_1=A,\qquad
 \ell_2=\sum_i c_i q_iY_i-\tfrac12\sum_i c_iq_i^2X_{y_i}^2 .
\]
They are independent because one $c_iq_i$ is nonzero. If $C\ne0$, use $\partial/\partial Z_n$ at every $n\ge3$. It kills earlier coefficients and gives $C$. If $C=0$ and $D\ne0$, at $n\ge3$ use the derivative in $Z_{n-1}$, interpreting the order-two derivative as $\sum_i\partial/\partial Y_i$. The derivative of the logarithm starts with
\[
 t^{n-1}(C-Dt+O(t^2)).
\]
Again the earlier coefficients are killed and the new one moves.

Suppose $C=D=0$. This is the case in which just marking the bare letters and taking one common weight-two variable could lose independence. Here
\begin{align*}
 \ell_3&=-\sum_i c_iq_i^2X_{y_i}Y_i+
             \tfrac13\sum_i c_iq_i^3X_{y_i}^3,\\
 \ell_4&=-\tfrac12\sum_i c_iq_i^2Y_i^2+
          \sum_i c_iq_i^3X_{y_i}^2Y_i-
             \tfrac14\sum_i c_iq_i^4X_{y_i}^4 .
\end{align*}
Choose an index $i_0$ with $c_{i_0}q_{i_0}\ne0$, set all $X_y=0$, put $Y_{i_0}=1$ and all other $Y_i=0$. The first and third differentials are independent on the $X$ variables, since the coefficients of $A$ sum to zero but are not all zero, and the third is a nonzero multiple of a single coordinate differential. The second and fourth are independent on the $Y$ variables for the same reason. The cross blocks vanish there. Thus the Jacobian has rank four. For $n\ge5$ differentiate in $Z_{n-2}$. The first possibly nonzero term of the logarithmic derivative is at order $n$, with coefficient
\[
 -\sum_i c_iq_i^2 Y_i+\sum_i c_iq_i^3X_{y_i}^2\ne0 .
\]
It is essential here that the $Y_i$ are separate. This completes the induction over $\C$ and hence the hypothesis of Lemma~\ref{lem:triangular}. No nonvanishing condition on a power of the character has been used. The argument remains valid when some of its values are zero.

All possible leading surface types have now been considered. Taking the maximal weight in a forest relation and its top dimension, the comparisons of Sections~\ref{sec:gen}--\ref{sec:monoid} and \ref{sec:abelian}, or the polynomial tests above, contradict the proposed relation. The weight-zero case is the nonzero unit in the integral monoid ring. This proves Theorem~\ref{thm:R}.

\subsection{From independent coefficients to differential transcendence}
\begin{lemma}\label{lem:diff}
Let $D$ be a commutative ring and $f=1+\sum_{n\ge1}a_nt^n\in D[[t]]$. If the $a_n$ are algebraically independent over $\Z$, then $f$ is differentially transcendental over $\Q(t)$ after rationalization. If $f$ is rational over $D$, it satisfies a nonzero differential polynomial over $\Q(t)$ after rationalization.
\end{lemma}
\begin{proof}
In the first case $\Q[a_1,a_2,\ldots]$ embeds in $\Q\otimes D$ by flat localization. Any relation on $f$ therefore holds in the series field over the fraction field of this polynomial subring, since every coefficient belongs already to the subring after clearing denominators in $t$. Choose a nonzero polynomial relation among the first $h+1$ jets of minimal total degree in the jet variables. Write $P_j$ for its formal partial derivatives evaluated on the jets. Differentiate its identity with respect to the independent coefficient $a_n$ for $n>h$, and divide by $t^n$. This gives
\[
 \sum_{j=0}^h P_j\,t^{-j}n(n-1)\cdots(n-j+1)=0 .
\]
The falling factorial at $j=0$ is one. As this polynomial in $n$ vanishes at infinitely many integers, all $P_j$ vanish. Some formal partial derivative is nonzero in characteristic zero and has smaller degree, a contradiction.

For a rational series normalize the denominator to constant term one. Bound numerator and denominator degrees by $p,q$ and replace their other coefficients, including the numerator constant, by $p+q+1$ independent parameters over $\Q$. In their rational function field over $\Q(t)$ the universal quotient and its derivatives through order $p+q+1$ are algebraically dependent by transcendence degree. Clear scalar denominators in $t$ in the resulting relation, then clear the powers of the universal denominator after substitution. This gives a polynomial identity in the parameters. Specialize to the rationalized coefficient ring, where the prescribed denominator is invertible as a series. The same nonzero differential polynomial over $\Q(t)$ annihilates the quotient. This last argument requires no domain assumption.
\end{proof}

\subsection{The rational side and conclusion}
If the count in Theorem~\ref{thm:main} is nonzero then Theorem~\ref{thm:R} applies to $\mu(a)$. Every relation in either preceding ring would map to one in $R$. The tree model gives independence of the direct coefficients, including the leaf. Lemma~\ref{lem:diff} gives differential transcendence and excludes rationality.

Conversely, when the count vanishes choose one smooth projective representative per non-uniruled birational class. By subtracting common dense opens the surface representatives cancel, up to terms of dimension at most one. A smooth projective uniruled complex surface is birational to $\PP^1\times C$ for a smooth projective curve $C$, allowing $\PP^1$ itself as base \cite[Chapter VI]{beausurf}. Its class thus differs from $(1+\LL)[C]$ by lower-dimensional terms. Applying the dense-open argument to curves reduces $a$ in $K$ itself to an integral combination of affine twists of points and smooth projective curves.

For a connected curve of genus $g$ and $n\ge\max(0,2g-1)$ the Abel map is a projective bundle and
\[
 [\Sym^n C]=[\Jac(C)](1+\LL+\cdots+\LL^{n-g}).
\]
Indeed a complex point normalizes a Poincaré bundle on $C\times\Pic^n(C)$, and Riemann--Roch and base change give a vector bundle of sections. Multiplication by $(1-t)(1-\LL t)$ therefore truncates the series to a polynomial without division by $\LL-1$. The point has series $(1-t)^{-1}$. Equation~\eqref{eq:affine} treats the twists. All numerators and denominators can be taken with constant one, so negative coefficients in the original sum preserve rationality by inversion. This gives rationality in all three rings and finishes the equivalence in Theorem~\ref{thm:main}. It also proves the same test for arbitrary elements of $R$ supported in degrees at most two by lifting each basis element to a smooth projective representative.

\section{Further free generators}\label{sec:more}
The remaining assertion of Theorem~\ref{thm:main} is purely algebraic. We give two versions to clarify the role of the first coefficient. Work in the polynomial model of Lemma~\ref{lem:free} with one leaf $x$, and put $x_m=(m,x)$ for $m\ge2$.

\begin{prop}\label{prop:sub}
Every nonconstant element of the free normalized pre-$\lambda$ ring on one leaf is a free generator. A family of polynomials in $\Z[x_2,x_3,\ldots]$ freely generates jointly if and only if it is algebraically independent over $\Z$.
\end{prop}
\begin{proof}
For the first assertion suppose first that the substituted polynomial $P$ is homogeneous of positive weight $d$. Its powers are independent because they have different weights and are nonzero. Induct on source weight $N$ to prove independence of all substituted tree variables. For $(m,F)$ of weight $N>1$ the part using variables of weight $dN$ is
\[
 \sum_{\wt(R)=dN/m}[R]F(P)\,(m,R).
\]
Here $F(P)$ is evaluation as a pre-$\lambda$ expression. All split terms use only variables of smaller weight. The rows for fixed $m$ have full rank by the preceding inductive independence of smaller forest monomials. Different $m$ have disjoint columns. Thus over the field of smaller-weight variables the new expressions are independent affine linear forms. This proves the induction. For an arbitrary nonconstant polynomial take its highest-weight part $P$. The term in weight $dN$ of a substituted source forest of weight $N$ is its evaluation on $P$ by the additive expansion of the operations. A constant contribution to any positive order strictly lowers that weight. Taking maximal weight in a relation proves the first assertion.

For the family assertion work with any finite subfamily $P_i$, since relations use finitely many leaves. Subtract constants, which amounts to an invertible translation of the source leaves. Let $\Psi$ be the substitution. Every nonempty source forest maps to a polynomial without constant term and without the bare variable $x$ as a polynomial variable. This follows by induction on the operations. A monomial $R$ occurring there can therefore never be the single leaf $x$, and $(m,R)$ is outside the set $\{x_j:j\ge2\}$.

Induct on maximal source weight $N$. The leaves are independent by hypothesis. At the next step take all non-leaf trees $(m,F)$ of weight at most $N$. Their ordinary linear parts at the origin in the target variables are
\[
 \sum_R[R]\Psi(F)\,(m,R).
\]
Split terms have ordinary degree at least two, including those from negative multiplicities. The displayed rows have full rank by independence in weights less than $N$, again separating columns by $m$. A Jacobian minor in variables outside the initial set is therefore nonzero at the origin. As a polynomial it is nonzero over $\Q(x_2,x_3,\ldots)$. In characteristic zero this proves algebraic independence of all these non-leaf images over that field. Indeed differentiating a minimal-degree relation with respect to the chosen variables would force every partial derivative of the relation to vanish on evaluation. Combining with independence of the leaves completes the induction. Necessity follows from the polynomial model.
\end{proof}

Taking the family of variables $x_m$ proves the countable statement in each ring of Theorem~\ref{thm:main}. Including $x$ would invalidate the simultaneous assertion already for $x,x_2$, algebraically independent but linked by $\sigma^2(x)=x_2$.

\begin{example}
Let $S,T$ be nonbirational smooth projective complex surfaces of nonnegative Kodaira dimension. For $a=[S]-[T]$ the ratio $Z_{[S]}/Z_{[T]}$ is differentially transcendental. This remains true after multiplying by any finite product of integral powers of curve series with substitutions $t\mapsto\LL^j t$. In contrast, if $S$ is blown up at one point the difference of the two classes is $\LL$, giving the rational factor $(1-\LL t)^{-1}$. These examples also explain why the criterion records net birational multiplicity.
\end{example}

\begin{remark}
The theorem does not address the ring obtained by making $\LL$ invertible. The detection map used here kills $\LL$. Also, the chain of implications from independent coefficients to irrationality uses scalar differential polynomials over $\Q(t)$, without assigning a derivation to choices of representatives of a motivic class.
\end{remark}


\begin{thebibliography}{99}
\small
\bibitem{aa} D. Arapura and S. Archava,
\emph{Kodaira dimension of symmetric powers}, \arx{math/0006107}.
\bibitem{bhpv} W. P. Barth, K. Hulek, C. A. M. Peters and A. Van de Ven,
\emph{Compact Complex Surfaces}, second edition, Ergebnisse der Mathematik 4, Springer, 2004.
\bibitem{beau} A. Beauville,
\emph{Variétés kählériennes dont la première classe de Chern est nulle},
J. Differential Geom. \textbf{18} (1983), 755--782.
\bibitem{beausurf} A. Beauville,
\emph{Complex Algebraic Surfaces}, second edition, London Mathematical Society Student Texts 34, Cambridge University Press, 1996.
\bibitem{brown} K. S. Brown,
\emph{Cohomology of Groups}, Graduate Texts in Mathematics 87, Springer, 1982.
\bibitem{ershov} A. V. Ershov,
\emph{Higher Brauer invariants and birational geometry. Generic connective $K$-theory, zero-cycles and symmetric powers}, \arx{2612.44275}.
\bibitem{ftvb} E. Ferrari, S. Tirabassi, M. Vodrup and J. Bergström,
\href{https://ems.press/content/serial-article-files/26651}{\emph{On the Brauer group of bielliptic surfaces}}, Doc. Math. \textbf{27} (2022), 383--425.
\bibitem{fogarty} J. Fogarty,
\href{https://doi.org/10.2307/2373541}{\emph{Algebraic families on an algebraic surface}},
Amer. J. Math. \textbf{90} (1968), 511--521.
\bibitem{fulton} W. Fulton,
\emph{Intersection Theory}, second edition, Ergebnisse der Mathematik 2, Springer, 1998.
\bibitem{ganz} D. Ganz,
\href{https://hexagonmath.org/pdf/2612.01162v1}{\emph{The Grothendieck ring of varieties is not reduced in characteristic zero}}, Hexagon 2612.01162v1, 2026.
\bibitem{gottsche} L. Göttsche,
\emph{Hilbert schemes of points on surfaces}, \arx{math/0304302}.
\bibitem{ghs} T. Graber, J. Harris and J. Starr,
\emph{Families of rationally connected varieties}, \arx{math/0109220}.
\bibitem{gkp} D. Greb, S. Kebekus and T. Peternell,
\emph{Singular spaces with trivial canonical class}, \arx{1110.5250}.
\bibitem{guenancia} H. Guenancia,
\emph{Semi-stability of the tangent sheaf of singular varieties}, \arx{1502.03711}.
\bibitem{kap} M. Kapranov,
\emph{The elliptic curve in the S-duality theory and Eisenstein series for Kac--Moody groups}, \arx{math/0001005}.
\bibitem{kr} V. Kharlamov and R. R\u asdeaconu,
\href{https://math.vanderbilt.edu/rasdear/Hilb2_surfaces-selecta.pdf}{\emph{On the maximality problem for the Hilbert square of real surfaces}}, Section 2.
\bibitem{kollar} J. Kollár,
\emph{Rational Curves on Algebraic Varieties}, Ergebnisse der Mathematik 32, Springer, 1996.
\bibitem{ll1} M. Larsen and V. A. Lunts,
\emph{Motivic measures and stable birational geometry}, \arx{math/0110255}.
\bibitem{ll2} M. Larsen and V. A. Lunts,
\href{https://doi.org/10.1112/S0010437X04000764}{\emph{Rationality criteria for motivic zeta-functions}}, Compos. Math. \textbf{140} (2004), 1537--1560.
\bibitem{mumford} D. Mumford,
\emph{Abelian Varieties}, Tata Institute of Fundamental Research Studies in Mathematics 5, Oxford University Press, 1970.
\bibitem{reid} M. Reid,
\emph{Young person's guide to canonical singularities}, in \emph{Algebraic Geometry, Bowdoin, 1985}, Proc. Sympos. Pure Math. \textbf{46}, Part 1 (1987), 345--414.
\bibitem{shein} V. Shein,
\emph{Singularities of symmetric powers and irrationality of motivic zeta functions}, \arx{2508.15065}.
\bibitem{purity} The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/0BJE}{\emph{Purity of branch locus}}, Tag 0BJE.
\bibitem{voisin} C. Voisin,
\emph{Hodge Theory and Complex Algebraic Geometry}, vol. I, Cambridge Studies in Advanced Mathematics 76, Cambridge University Press, 2002.
\bibitem{yau} S.-T. Yau,
\emph{On the Ricci curvature of a compact Kähler manifold and the complex Monge--Ampère equation, I}, Comm. Pure Appl. Math. \textbf{31} (1978), 339--411.
\end{thebibliography}
\end{document}